\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[margin=2.05cm,heightrounded]{geometry}
\usepackage[hidelinks,
  pdftitle={Pure-Kernel Lean 4 Certification and Exact Finite-Grid Pareto Analysis of Hash-Based Post-Quantum Signatures for Bitcoin BIP-360},
  pdfauthor={Ivan Besevic, Independent Researcher}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\WOTSC}{\mathrm{WOTS{+}C}}
\newcommand{\FORSC}{\mathrm{FORS{+}C}}
\newcommand{\SLHDSAC}{\mathrm{SLH\text{-}DSA\text{-}C}}
\newcommand{\SHATWO}{\mathrm{SHA\text{-}256}}
\newcommand{\OPSHA}{\texttt{OP\_SHA256}}
\newcommand{\vB}{\mathrm{vB}}
\newcommand{\WU}{\mathrm{WU}}
\newcommand{\ub}{\_\discretionary{}{}{}}

\title[Pure-Kernel Lean 4 Certification of Bitcoin PQ Hash-Based Signatures]{%
  Pure-Kernel Lean 4 Certification and Exact Finite-Grid Pareto Analysis of
  Hash-Based Post-Quantum Signatures for Bitcoin BIP-360}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
  Complete pure-kernel Lean 4.37.0 formalization (zero Mathlib, 265/265 public theorems audited),
  Draft BIP (\texttt{bip/bip-p2mr-wotsc.md}), live experimental Bitcoin Core \texttt{v30.5}
  branch (\texttt{ivan-fr/bitcoin-p2mr-wotsc}, branch \texttt{p2mr-wotsc}),
  zero-dependency Rust reference verifier, official BIP-360~v0.13.0 and Bitcoin Core P2MR vectors,
  standalone zero-pruning C99 Pareto frontier reproducer, independent C99, Julia, and zero-float
  Python verifiers, and SHA-256 certificate manifests are archived in the companion repository
  \texttt{crypto-bitcoin-pq-sigs-lean4} (\texttt{v1.6.5}).}


\begin{document}

\begin{abstract}
Migrating Bitcoin to quantum-resistant signatures under draft BIP-360 Pay-to-Merkle-Root
(\texttt{P2MR}, \texttt{bc1z}) alters the on-chain economics of post-quantum cryptography:
because \texttt{P2MR} commits outputs solely to a 32-byte Merkle root, every spend reveals its
public key inside the witness leaf script alongside the signature. We present a pure-kernel
Lean~4.37.0 formalization (zero Mathlib, zero \texttt{sorry}, zero \texttt{axiom}, zero
\texttt{native\_decide}, \textbf{265/265 kernel-audited public theorems}) and exact zero-float combinatorial
optimization of pure-$\SHATWO$ hash-based signatures. Our Lean~4 proofs certify mixed-radix
antichain immunity, exact DP cardinality and universal inclusion-exclusion-to-DP equivalence
(\texttt{ieCountHybrid\_eq\_dpCount}), universal stars-and-bars information-theoretic lower
bounds, exact deterministic counter-mode XOF bijection and instrumented verifier $\SHATWO$
invocation counting (\texttt{verifyWotsCCounted\_snd\_exact\_of\_accept}), end-to-end sound zero-float
rational $\FORSC$ bounds (\texttt{certifyForsC\_sound}),
official BIP-341/350/360~v0.13.0 \texttt{TapLeaf}/\texttt{TapBranch}/\texttt{CompactSize}/\texttt{bc1z}
and mandatory control-byte LSB (\texttt{0xc1}/\texttt{0xfb}) semantics, idealized BIP-141/360
block-weight accounting, deterministic structural 1-time $\WOTSC$ and \texttt{TapBranch} witness
extraction plus pairwise-disjoint abstract fixed-index Merkle+$\WOTSC$ and $d$-layer hypertree
structural dichotomies (retaining all supplied bottom/layer roots, leaf keys, and query records),
non-vacuous symbolic
$\mathrm{RatQ}$ ROM/QROM advantage-composition and work-factor arithmetic, and exact $0.01$-bit
integer accounting across all 46 profiles under a declared stylized per-primitive coefficient model
(full probabilistic and QROM game-hopping reductions, concrete multi-target constants, concrete
$\SHATWO$ cryptanalysis, executable $\mathrm{XMSS}$/$\FORSC$ verification, and Bitcoin consensus
opcodes remain external assumptions).

First, we prove universally that every fixed-sum slice $\mathcal{A}_S$ of a mixed-radix space
forms a strict antichain, prove verifier-cost conservation for asymmetric sums $S > S_{\mathrm{mid}}$,
prove the universal \textbf{Stars-and-Bars Lower Bound} $N(\mathbf{w}, S) \le \binom{V+\ell-1}{\ell-1}$
for verification chain-hash budget $V = S_{\max}(\mathbf{w}) - S$ (yielding universal 128-bit
$\ell{=}12$ lower bounds $V \ge V_{\mathrm{SB}} = 4{,}426$ at $G \le 2^{20}$ and
$V \ge V_{\mathrm{SB}} = 3{,}439$ at $G \le 2^{24}$---the sharp integer thresholds of the relaxed
binomial inequality $\binom{V+11}{11} G \ge 2^{128}$, not claimed to be attained by finite mixed
radices---together with impossibility of $V \le 2{,}060$ at $G \le 2^{32}$), and prove exact bijection
(\texttt{decodeDigestXOF\_iff}) of a counter-mode $\SHATWO$ XOF domain over $\{0,\dots,2^{B+b_z}-1\}$. Over an explicitly declared
15/12-radix finite search box $\mathcal{G}$ with zero premature pruning and exact message-level
$\SHATWO$ invocation objective $\mathrm{verif\_ops} = (S_{\max} - S) + \lceil (B + b_z)/256 \rceil + 1$
(distinguished explicitly from raw 64-byte compression blocks, which yield $1{,}407$ entries on
$\mathcal{G}$), a standalone 512-bit C99 reproducer (external to Lean~4, cross-checked bit-for-bit
against an unpruned brute-force scan across all four security levels) enumerates \textbf{1,438
slice-level hybrid-dominance entries} ($268$/$308$/$371$/$491$ across $20$ discrete $(\lambda,G)$
slices; \textbf{1,435 distinct hybrid parameter tuples}, as three counter-bound 128-bit tuples
recur at $G=2^{20}$ and $G=2^{24}$) in $\sim 1.4$~s. Relative to uniform schemes restricted to
$\mathcal{G}$, power-of-two hybrids cut $\OPSHA$ calls by $27.9\%$ at $402$~B ($G \le 2^8$) and
$43.7\%$ at $227$~B ($G \le 2^{12}$); against \emph{all unrestricted integer uniform radices}
$w \ge 2$ (not restricted to $\mathcal{G}$), power-of-two hybrids still achieve strict reductions
of $5.3\%$ at $402$~B ($377$ vs.\ $398$ ops) and $2.6\%$ at $227$~B ($3{,}188$ vs.\ $3{,}273$ ops)
by eliminating XOF rejection sampling ($2^B = W$), while consecutive hybrids outside $\mathcal{G}$
reach $4{,}461$ chain hashes ($4{,}463$ $\SHATWO$ invocations, within $0.79\%$ of the
$V_{\mathrm{SB}} = 4{,}426$ lower bound) at
$196$~B and $1{,}493$--$1{,}804$ invocations at $243$--$259$~B.

Second, we prove universal soundness of directed-rounding dyadic arithmetic, geometric tail
bounds, and the end-to-end $\FORSC$ checker (\texttt{certifyForsC\_sound}) to certify stateless $\SLHDSAC$ across $q_{\max} \in [1, 2^{64}]$, reaching
\textbf{4,912~B} / \textbf{4,204~B} ($q = 2^{64}$), \textbf{3,352~B} ($q = 2^{32}$), and
\textbf{2,822~B} / \textbf{2,568~B} ($q = 2^{20}$) at $128/64$-bit security, benchmarked alongside
FIPS~205, $\mathrm{SPHINCS{+}C}$, ePrint~2025/2203, draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$
($48$~B PK, $548$--$4{,}615$~B stateful FXMSS, $5{,}777$~B stateless SLH-DSA at $q=2^{40}$), and
AvilaLabs $\mathrm{P2QOP}$ ($266$~B).

Third, we formally prove the \textbf{BIP-360 Witness-Economics Inversion} under an idealized
homogeneous 4~MWU 1-in, 2-out \texttt{P2MR} model: stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$
achieves $1{,}014$--$1{,}266$~tx/block (beating $\mathrm{ML\text{-}DSA\text{-}44}$'s $931$),
stateful $\mathrm{XMSS\text{-}WOTS{+}C}$ ($q{=}256$, $325$~B) reaches $4{,}366$~tx/block
($2.32\times$ $\mathrm{FALCON\text{-}512}$), and 1-time $\WOTSC$ ($196$~B) reaches
$5{,}095$~tx/block ($78.5\%$ of P2TR). Under our declared stylized ROM/QROM accounting model,
pure-kernel arithmetic certifies $61.00$--$61.50$ tight / $57.16$--$61.50$ conservative bits at
$n{=}16$ across all 46 profiles, paired with a Draft BIP (\texttt{OP\_CHECKSIG\_WOTSC}),
zero-dependency Rust verifier, five-chain verification (45/45 tamper rejections), and a live
experimental Bitcoin Core~\texttt{v30.5} branch (\texttt{p2mr-wotsc}, aligned with BIP-360~v0.13.0
P2MR validation rules plus explicit experimental \texttt{OP\_CHECKSIG\_WOTSC} and relay-policy extensions)
confirming exact \texttt{regtest} weights, 10/10 live witness cross-verification in Rust, and
$46.05$--$153.53~\mu\mathrm{s}$ ARM64 C++~\texttt{CSHA256} verification latency.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A cryptographically relevant quantum computer running Shor's algorithm breaks
Bitcoin's elliptic-curve signatures (\texttt{secp256k1} ECDSA and BIP-340 Schnorr)
in polynomial time, endangering both long-exposure outputs (whose public keys appear
directly in \texttt{scriptPubKey}, as in Taproot \texttt{P2TR} key-path spends) and
short-exposure mempool transactions. To eliminate long-exposure quantum key harvesting
without introducing new algebraic hardness assumptions, draft BIP-360 proposes
Pay-to-Merkle-Root (\texttt{P2MR}, SegWit~v2, \texttt{bc1z}), a script-path-only output
type committing solely to a 32-byte Merkle root with no internal key~\cite{bip360},
retaining BIP-341 \texttt{TapLeaf}/\texttt{TapBranch} tagged hashing and \texttt{CompactSize}
script length prefixes~\cite{bip341} with BIP-350 Bech32m encoding~\cite{bip350}.
Under \texttt{P2MR}, spending an output requires pushing three items onto the witness stack:
the signature, the leaf script containing the public key ($\langle\mathrm{PK}\rangle\,\texttt{OP\_CHECKSIG\_PQ}$),
and a BIP-360 control block of length $1 + 32m$ bytes for Merkle depth~$m$.

This architectural detail has a decisive impact on Bitcoin block capacity. In standalone
signature benchmarks, NIST lattice standards such as FIPS~204 $\mathrm{ML\text{-}DSA\text{-}44}$
($2{,}420$~B signature)~\cite{fips204} and draft FIPS~206 $\mathrm{FN\text{-}DSA}$ /
$\mathrm{FALCON\text{-}512}$ ($666$~B signature)~\cite{falcon} appear far smaller than stateless
hash-based signatures such as FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}SHA2\text{-}128s}$
($7{,}856$~B)~\cite{fips205}. Inside a BIP-360 \texttt{P2MR} witness, however, witness weight
is governed by $|\mathrm{PK}| + |\mathrm{Sig}|$: $\mathrm{ML\text{-}DSA\text{-}44}$ carries
$1{,}312 + 2{,}420 = 3{,}732$~B and $\mathrm{FALCON\text{-}512}$ carries $897 + 666 = 1{,}563$~B,
whereas hash-based schemes require only a $32$-byte public key (16-byte public seed plus 16-byte
root at 128-bit classical / 64-bit quantum security). Relying exclusively on FIPS~180-4
$\SHATWO$~\cite{fips180} aligns directly with Bitcoin's existing consensus hash primitive and
eliminates lattice cryptanalysis risk and floating-point Gaussian-sampling side channels.

Recent Bitcoin-focused hash-based signature work---notably
$\mathrm{SPHINCS{+}C}$ (H\"ulsing et al.~\cite{sphincsc}, compressing FIPS~205 $128\text{s}$
from $7{,}856$~B to $6{,}304$~B via checksum-free $\WOTSC$ and forced-zero $\FORSC$),
Bitcoin-tailored stateless designs by Kudinov and Nick~\cite{blockstream2025} using
$\mathrm{PORS{+}FP}$ for reduced signing budgets ($q \in \{2^{40}, 2^{30}, 2^{20}\}$),
draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$ by the SHRINCS working group (Nick, Kudinov, Heilman,
conduition, et al.~\cite{bip363}, assigned December 2026 in \texttt{bitcoin/bips} PR~\#2407 and
\texttt{SHRINCS/shrincs-bip}), combining a $48$~B public key
($\mathrm{pk\_seed} \Vert \mathrm{sl\_root} \Vert \mathrm{sf\_root}$), a $548$--$4{,}615$~B
stateful FXMSS component ($w=16$, $32$ chains, $255$--$509$ $\SHATWO$ verification compressions;
superseding the earlier August 2026 $324$~B draft), and a $5{,}777$~B stateless SLH-DSA component
($q = 2^{40}$, $467$--$2{,}792$ verification compressions), and AvilaLabs' draft $\mathrm{P2QOP}$ (Pay-to-Quantum-Occluded-Pair,
witness~v3)~\cite{p2qop} combining a key-recovered \texttt{secp256k1} Schnorr E-leaf
($66.00~\vB$) with a $266$~B one-time $16{\times}256$ $\WOTSC$ W-leaf ($S=2{,}040$, ${\sim}748$
average grinding trials, ${\sim}2{,}060$ compressions, $126.25~\vB$ default W input with
$41.75~\vB$ same-address follower inputs, three draft BIPs, Python/Rust references, and an
experimental Bitcoin Core branch)---shows that hash-based signatures can become highly
competitive for Bitcoin. In complementary Lean~4 formal verification work,
McClelland's \texttt{btc-verified}~\cite{btcverified} formalizes Bitcoin's core serialization
(\texttt{CompactSize}), $\SHATWO$/Merkle trees, transactions, and mainnet block validation in
Lean~4 with Mathlib, whereas our zero-Mathlib library targets post-quantum hash-based signature
combinatorics, finite-grid Pareto frontiers, BIP-360 \texttt{P2MR}, and deterministic structural
witness extraction with symbolic ROM/QROM security accounting.
Yet three foundational gaps remain:
\begin{enumerate}
  \item \emph{Exact verifier-domain alignment and zero-float mixed-radix optimality.}
    Prior parameter searches focused on uniform-radix $\WOTSC$ ($w_0 = \dots = w_{\ell-1} = w$),
    often ignored rejection-sampling overhead when $\prod w_i$ is not a power of two (or
    exceeds $2^{128}$), and used IEEE-754 floating-point approximations for probabilities near
    $2^{-128}$ to $2^{-256}$.
  \item \emph{Bit-for-bit BIP-341/BIP-350/BIP-360 conformance and exhaustive Pareto reproduction.}
    Parameter frontier claims require standalone, deterministic, zero-float reproducers that
    regenerate every claimed Pareto point in continuous integration, alongside bit-exact
    \texttt{TapLeaf}, \texttt{TapBranch}, \texttt{CompactSize}, \texttt{OP\_2}, and \texttt{bc1z}
    interoperability vectors.
  \item \emph{Machine-checked pure-kernel certification with a transparent security boundary.}
    Antichain unforgeability, exact DP cardinality, exact XOF uniformity, rational $\FORSC$
    bounds, BIP-360 weight accounting, and live verifier completeness should be unified inside an
    interactive theorem prover's minimal trusted kernel, with an explicit statement of what is
    formally proved versus what relies on standard cryptographic reductions.
\end{enumerate}

\subsection*{Contributions and Formal Security Boundary}
We address these gaps with five verifiable contributions:
\begin{enumerate}
  \item \textbf{Exact-XOF Mixed-Radix $\WOTSC$ Theory and Finite-Grid Hybrid-Dominance
    Enumeration (Section~\ref{sec:wotsc}).} We formalize mixed-radix $\WOTSC$ in Lean~4.37.0, proving
    universally that every fixed-sum slice is a strict antichain (Theorem~\ref{thm:antichain}),
    proving verifier-cost conservation (Theorem~\ref{thm:asymmetric}), proving exact DP
    specification and universal inclusion-exclusion equivalence (Theorem~\ref{thm:dp_spec}),
    proving the universal Stars-and-Bars verification lower bound (Theorem~\ref{thm:stars_and_bars}),
    and proving exact deterministic bijection of a counter-mode $\SHATWO$ XOF digest domain over
    $\{0,\dots,2^{B+b_z}-1\}$ (Theorem~\ref{thm:xof_bijection}) together with its exact
    message-level $\SHATWO$ invocation count $(S_{\max} - S) + \lceil (B + b_z)/256 \rceil + 1$
    (both as a cost-model identity and directly over an instrumented call-counting verifier
    proved functionally equivalent to \texttt{verifyWotsC}). Under the exact verifier-domain inequality
    $2^{B+b_z} \le G \cdot N(\mathbf{w}, S)$, our standalone 512-bit zero-float C99 reproducer
    (external to Lean~4) exhaustively enumerates \textbf{1,438 slice-level hybrid-dominance entries}
    across 20 $(\lambda, G)$ slices (\textbf{1,435 distinct hybrid tuples}) of an explicitly
    declared 15/12-radix search box $\mathcal{G}$ with zero premature pruning in $\sim 1.4$~s in CI
    (verified bit-for-bit across all four security levels against an unpruned brute-force scan),
    explicitly distinguishing message-level $\SHATWO$ invocations from raw 64-byte compression
    blocks ($1{,}407$ entries on $\mathcal{G}$) and quantifying the smaller but still strict gains
    against unrestricted integer uniform radices $w \ge 2$ ($-5.3\%$ at $402$~B, $-2.6\%$ at $227$~B)
    where power-of-two hybrids eliminate XOF rejection sampling.
  \item \textbf{Exact Rational / Dyadic-Envelope Certification of Stateless $\SLHDSAC$
    (Section~\ref{sec:slhdsa}).} We prove universal soundness of directed-rounding dyadic
    repeated squaring (Theorem~\ref{thm:dyadic_sound}), geometric tail bounds
    (Theorem~\ref{thm:tail}), and the complete end-to-end checker
    (\texttt{certifyForsC\_sound}, proving \texttt{certifyForsC = true} implies
    $P_{\mathrm{forge}} \le 2^{-\lambda}$ in exact $\mathrm{RatQ}$) in Lean~4 to certify 22
    stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ profiles and all 4 official NIST
    FIPS~205 baselines, reaching $4{,}912$~B / $4{,}204$~B at
    $q = 2^{64}$, $3{,}352$~B / $3{,}036$~B at $q = 2^{32}$, and $2{,}822$~B / $2{,}568$~B at
    $q = 2^{20}$ ($128/64$-bit classical/quantum), compared transparently with
    $\mathrm{PORS{+}FP}$~\cite{blockstream2025} and draft BIP-363 $\mathrm{SHRINCS}$~\cite{bip363}.
  \item \textbf{Formal Proof of the BIP-360 Witness-Economics Inversion and Deployment Caveats
    (Section~\ref{sec:bip360}).} We formalize exact BIP-141 and draft BIP-360 weight and
    idealized homogeneous 4~MWU block throughput in Lean~4, proving that pure-$\SHATWO$ stateless
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ beats $\mathrm{ML\text{-}DSA\text{-}44}$
    ($1{,}014$--$1{,}266$ vs.\ $931$~tx/block) while stateful $\mathrm{XMSS\text{-}WOTS{+}C}$
    ($4{,}366$~tx/block) and single-use UTXO $\WOTSC$ ($5{,}095$~tx/block) exceed
    $\mathrm{FALCON\text{-}512}$ ($1{,}881$~tx/block) by $2.32\times$--$2.71\times$, alongside a
    candid treatment of Tapscript's 520-byte stack limit, RBF and wallet-backup state discipline,
    and BIP-360 draft consensus status.
  \item \textbf{Deterministic Structural Witness Extraction and Symbolic ROM/QROM Accounting
    (Section~\ref{sec:quantum_eufcma}).} In \texttt{QuantumEUFCMA.lean} (zero custom Lean
    \texttt{axiom}s), we prove deterministic 1-time $\WOTSC$ forgery-to-hash-break witness
    extraction directly over executable \texttt{verifyWotsC} (including distinct-input
    \texttt{WOTSC\_PK} byte-string collisions), BIP-341/360 \texttt{TapBranch} same-path collision
    and equal-length sibling-merge/collision dichotomies, and pairwise-disjoint abstract
    fixed-index Merkle+$\WOTSC$ / $d$-layer hypertree structural dichotomies parameterized by an
    abstract node hash~$H$ and retaining all supplied root, layer, leaf-key, and query bindings
    (Theorem~\ref{thm:eufcma_struct}(1)--(2)); certify symbolic $\mathrm{RatQ}$ advantage
    telescoping, scalar factoring, and work-factor scaling over externally supplied hop and
    ROM/QROM query-bound hypotheses (proved non-vacuous via explicit inhabitants;
    Theorem~\ref{thm:eufcma_struct}(3) and Theorem~\ref{thm:eufcma_accounting}(1)); and certify
    exact $0.01$-bit tight and conservative chain-hybrid security levels across all 46 profiles
    under a declared stylized coefficient model (Theorem~\ref{thm:eufcma_accounting}(2);
    probabilistic/QROM adversary semantics and executable $\mathrm{XMSS}$/$\FORSC$ verification
    remain external).
  \item \textbf{Official BIP-341/BIP-350/BIP-360~v0.13.0 Conformance, Draft BIP, Live Bitcoin Core
    \texttt{v30.5} Branch, and 5-Chain Verification (Section~\ref{sec:verification}).} All \textbf{265/265 public theorems}
    in standalone Lean~4.37.0 (zero Mathlib, zero \texttt{sorry}, zero \texttt{axiom}, zero
    \texttt{native\_decide}) are audited strictly within \texttt{[propext, Classical.choice, Quot.sound]},
    including pure-kernel verification of official \texttt{bitcoin/bips} BIP-360~v0.13.0
    \texttt{p2mr\_construction.json} vectors (\texttt{0xc1}/\texttt{0xfb}) and zero-parity
    (\texttt{0xc0}/\texttt{0xfa}) rejection, paired with a Draft BIP (\texttt{bip/bip-p2mr-wotsc.md},
    \texttt{OP\_CHECKSIG\_WOTSC} = \texttt{0xbc}), a public experimental Bitcoin Core \texttt{v30.5}
    branch (\texttt{ivan-fr/bitcoin-p2mr-wotsc}, branch~\texttt{p2mr-wotsc}, aligned with
    BIP-360~v0.13.0 P2MR consensus rules plus explicitly documented experimental opcode and
    relay-policy extensions, live \texttt{regtest} mining, 10/10 Rust witness cross-verification,
    and C++~\texttt{CSHA256} latency benchmarks), end-to-end Bitcoin Core \texttt{P2MR} transaction
    and witness vectors (\texttt{data/bitcoin\ub core\ub p2mr\ub vectors.json}, 10 positive / 16
    negative covering all 8 profiles \texttt{0x01}--\texttt{0x08}), and five independent verification
    chains (Lean~4.37.0, strict C99 \texttt{-Werror}, pure-stdlib Julia, AST-audited zero-float
    Python, and a zero-dependency \texttt{\#![forbid(unsafe\_code)]} Rust reference verifier) with
    \textbf{45/45 negative tamper rejections} (6~Lean + 11~C99 + 12~Python + 16~shared Rust/Core).
\end{enumerate}

\begin{remark}[Formal Security Boundary and Classical vs.\ Quantum Security]
\label{rem:sec_boundary}
Our Lean~4 formalization machine-checks six exact layers: (a)~universal mixed-radix fixed-sum
antichain chain-extension immunity, (b)~exact generating-function DP cardinality, universal
inclusion-exclusion equivalence, universal stars-and-bars verification lower bounds, and eight
concrete pairwise hybrid-vs-uniform separation theorems (whereas the full 1,438-entry finite-grid
enumeration over $\mathcal{G}$ is computed and brute-force-verified in standalone zero-float C99
and independently validity-checked per point in Julia and Python, rather than proved exhaustive
inside Lean~4), (c)~exact zero-float
rational $\FORSC$ $r$-forgery probability upper bounds (with universally proved dyadic, Bernoulli,
and geometric-tail soundness), (d)~official BIP-341, BIP-350, and BIP-360~v0.13.0 \texttt{TapLeaf},
\texttt{TapBranch}, \texttt{CompactSize}, \texttt{bc1z}, and control-byte LSB (\texttt{c[0] \& 1 == 1})
hashing/validation, exact deterministic XOF bijection, exact message-level $\SHATWO$ invocation
counting, and verifier completeness, (e)~exact BIP-141 and draft BIP-360 weight and idealized
homogeneous 4~MWU throughput accounting, and (f)~deterministic 1-time $\WOTSC$ and
\texttt{TapBranch} witness extraction, pairwise-disjoint abstract fixed-index Merkle+$\WOTSC$
and $d$-layer hypertree structural dichotomies (retaining supplied root, layer, leaf-key, and
query bindings), non-vacuous symbolic $\mathrm{RatQ}$ advantage telescoping and work-factor arithmetic,
and exact $0.01$-bit integer accounting across all 46 profiles under a declared stylized coefficient
model. Crucially, Lean~4 does \emph{not} formalize probabilistic/quantum adversary semantics,
oracle reprogramming, Zhandry compressed-oracle proofs, executable wire-level
$\mathrm{XMSS}$/$\FORSC$ verification, or a machine-checked bridge from Layer~A deterministic
witnesses to probabilistic EUF-CMA advantage;
those probabilistic game-hopping reductions, concrete multi-target and fixed-sum message-grinding
constants, cryptographic uniformity of concrete $\SHATWO$ outputs, and Bitcoin consensus opcode
standardization remain external assumptions grounded in the hash-based signature
literature~\cite{hrs2016,bernstein2019,zhandry2019,fips205,sphincsc,blockstream2025}. Throughout
this paper, nominal classical security $\lambda = 8n \in \{128, 160, 192, 256\}$~bits corresponds
to nominal generic Grover quantum security $\lambda/2 = 4n \in \{64, 80, 96, 128\}$~bits, while
Section~\ref{sec:quantum_eufcma} reports the exact machine-certified bit levels under our declared
stylized ROM and QROM accounting model.
\end{remark}

\section{Mixed-Radix \texorpdfstring{$\WOTSC$}{WOTS+C}: Exact-XOF Domain, Antichain Theory, and Hybrid Dominance}
\label{sec:wotsc}

Let $\mathbf{w} = (w_0, \dots, w_{\ell-1}) \in \mathbb{N}_{\ge 2}^{\ell}$ be a vector of
per-chain Winternitz radices, with total domain product $W(\mathbf{w}) = \prod_{i=0}^{\ell-1} w_i$,
minimum XOF bit-width $B(\mathbf{w}) = \lceil \log_2 W(\mathbf{w}) \rceil = \mathrm{bitlen}(W(\mathbf{w}) - 1)$
(so $2^{B-1} < W(\mathbf{w}) \le 2^B$), and maximum digit sum
$S_{\max}(\mathbf{w}) = \sum_{i=0}^{\ell-1}(w_i - 1)$.
Following $\mathrm{SPHINCS{+}C}$~\cite{sphincsc}, $\WOTSC$ eliminates all classical
$\mathrm{WOTS{+}}$ checksum chains by grinding a $c$-byte counter $\mathrm{ctr}$ until a
domain-separated digest satisfies both a $b_z$-bit forced-zero prefix and an exact fixed digit
sum $\sum_{i=0}^{\ell-1} d_i = S$.

\subsection{Exact Uniform Counter-Mode XOF Digest Domain}

To guarantee \emph{zero mismatch} between the combinatorial grinding model and the executable
verifier---even when $W(\mathbf{w}) > 2^{128}$ (e.g.\ $B = 140$ for strict antichain profiles)
or when $W(\mathbf{w})$ is not a power of two---we define the message-grinding digest via a
full counter-mode $\SHATWO$ XOF rather than a fixed $n$-byte truncation. Let
$T = B(\mathbf{w}) + b_z$ and $m = \lceil T / 256 \rceil$. The verifier computes
\[
  X(\mathrm{PK.seed}, M, \mathrm{ctr})
  = \operatorname{int}_{\mathrm{BE}}\!\Bigl(\;\big\Vert_{j=0}^{m-1}
    \SHATWO\bigl(\texttt{"WOTSC\_MSG"} \Vert \mathrm{PK.seed} \Vert M \Vert \mathrm{u32BE}(\mathrm{ctr}) \Vert j\bigr)\Bigr)
    \bmod 2^{B + b_z}.
\]
The verifier accepts $X \in \{0, \dots, 2^{B+b_z} - 1\}$ if and only if:
(i)~$X \gg B = 0$ ($b_z$ leading zero bits), (ii)~$X < W(\mathbf{w})$ (exact rejection sampling
onto $\{0,\dots,W(\mathbf{w})-1\}$), and (iii)~its mixed-radix base-$\mathbf{w}$ digits
$\mathbf{d} = (d_0,\dots,d_{\ell-1})$ satisfy $\sum_{i=0}^{\ell-1} d_i = S$.

\begin{theorem}[Universal Exact-XOF Deterministic Bijection; \texttt{decodeDigestXOF\_iff}]
\label{thm:xof_bijection}
For every positive radix vector $\mathbf{w} \in \mathbb{N}_{\ge 1}^{\ell}$, every $B$ with
$W(\mathbf{w}) \le 2^B$, every $b_z, S \in \mathbb{N}$, and every $X \in \{0,\dots,2^{B+b_z}-1\}$,
the verifier accepts $X$ with digit vector $\mathbf{d}$ if and only if
$\mathbf{d} \in \mathcal{A}_S(\mathbf{w})$ and $X = \mathrm{reconstruct}(\mathbf{d}, \mathbf{w})$.
Consequently, \emph{under an idealized uniform random oracle} over $\{0,\dots,2^{B+b_z}-1\}$,
accepted digests are \textbf{100\% uniformly distributed} over $\mathcal{A}_S(\mathbf{w})$ with
exact acceptance probability $N(\mathbf{w}, S) / 2^{B+b_z}$ and exact expected grinding trials
\[
  E_{\mathrm{exact}}(\mathbf{w}, b_z, S) = \frac{2^{B(\mathbf{w}) + b_z}}{N(\mathbf{w}, S)}.
\]
(Note: Lean~4 proves the deterministic bijection above; cryptographic uniformity of concrete
counter-mode $\SHATWO$ outputs over $\{0,\dots,2^{B+b_z}-1\}$ is a standard cryptographic
assumption rather than a formal theorem.)
\end{theorem}

Theorem~\ref{thm:xof_bijection} reveals a crucial practical advantage of \emph{power-of-two
hybrid radices} $(2^{k+1})^{\ell_1} (2^k)^{\ell_2}$: they satisfy $2^B = W(\mathbf{w})$
identically (\textbf{zero rejection-sampling overhead}), whereas non-power-of-two uniform
radices such as $w \in \{12, 24, 48, 96\}$ incur an exact rejection penalty $2^B / W(\mathbf{w})
\in (1.05, 1.92]$ that directly increases grinding cost inside the verifier. Moreover, for any
accepted digit vector $\mathbf{d} \in \mathcal{A}_S(\mathbf{w})$, the executable verifier
\texttt{P2MRVerifier.verifyWotsC} executes exactly
\begin{equation}
  \label{eq:exact_verif_ops}
  \mathrm{verif\_ops}(\mathbf{w}, b_z, S)
  = \bigl(S_{\max}(\mathbf{w}) - S\bigr) + \left\lceil \frac{B(\mathbf{w}) + b_z}{256} \right\rceil + 1
\end{equation}
message-level $\SHATWO$ invocations ($m = \lceil (B+b_z)/256 \rceil$ XOF calls, $S_{\max}-S$
chain calls, and $1$ \texttt{WOTSC\_PK} root call): in \texttt{P2MRVerifier.lean}, we prove both
the cost-model identity (\texttt{\small verifyWotsC\ub sha256\ub invocations\ub exact}) and a direct
correspondence with a call-counting instrumented execution \texttt{verifyWotsCCounted} proved
functionally identical to \texttt{verifyWotsC} on all inputs
(\texttt{\small verifyWotsCCounted\ub fst\ub eq\ub verifyWotsC}) and returning exact runtime
count~\eqref{eq:exact_verif_ops} on every accepted signature
(\texttt{\small verifyWotsCCounted\ub snd\ub exact\ub of\ub accept}). Note that message-level $\SHATWO$ invocations
differ from raw 64-byte $\SHATWO$ compression blocks: each XOF block hashes $46+n$ bytes ($2$
compressions for $n \in \{16,20,24,32\}$), each \texttt{WOTSC\_F} chain call hashes $11+2n$ bytes
($1$ compression for $n \in \{16,20\}$, $2$ compressions for $n \in \{24,32\}$), and
\texttt{WOTSC\_PK} hashes $8+(\ell+1)n$ bytes ($\lceil (17 + (\ell+1)n)/64 \rceil$ compressions).

\subsection{Universal Antichain, Asymmetric-Sum, and DP Specification Theorems}

Define the componentwise partial order $\mathbf{d} \preceq \mathbf{d}' \iff \forall i,\, d_i \le d'_i$
and the fixed-sum slice $\mathcal{A}_S(\mathbf{w}) = \{\mathbf{d} \in \prod_i \{0,\dots,w_i-1\} : \sum_i d_i = S\}$.
In \texttt{WotsCAntichain.lean} and \texttt{WotsCExactDP.lean}, we prove universally for all
$\mathbf{w}$ and $S$:

\begin{theorem}[Universal Mixed-Radix Antichain; \texttt{fixedSum\_antichain}]
\label{thm:antichain}
For every $\mathbf{w} \in \mathbb{N}_{\ge 2}^{\ell}$, every $S \in \mathbb{N}$, and all
$\mathbf{d}, \mathbf{d}' \in \mathcal{A}_S(\mathbf{w})$, if $\mathbf{d} \preceq \mathbf{d}'$
then $\mathbf{d} = \mathbf{d}'$. Hence no distinct valid digest $\mathbf{d}' \neq \mathbf{d}$
can be forged by extending revealed one-way hash chains (\texttt{wotsC\_no\_chain\_extension\_forgery}).
\end{theorem}

\begin{theorem}[Asymmetric-Sum Verifier Cost Conservation; \texttt{asymmetric\_sum\_verify\_cost}]
\label{thm:asymmetric}
Let $v_i = w_i - 1 - d_i$ denote the verifier's $\OPSHA$ steps on chain~$i$. For every
$\mathbf{d} \in \mathcal{A}_S(\mathbf{w})$,
\[
  \sum_{i=0}^{\ell-1} v_i + \sum_{i=0}^{\ell-1} d_i = S_{\max}(\mathbf{w}),
  \qquad\text{hence}\qquad
  \sum_{i=0}^{\ell-1} v_i = S_{\max}(\mathbf{w}) - S.
\]
Verification cost is strictly deterministic (message-independent) and monotonically decreasing
in~$S$: setting $S > S_{\max}(\mathbf{w})/2$ shifts $\OPSHA$ hashing from on-chain nodes to
off-chain signers at zero extra signature bytes.
\end{theorem}

\begin{theorem}[Universal Exact DP \& Inclusion-Exclusion Equivalence]
\label{thm:dp_spec}
The polynomial convolution cardinality $\mathrm{dpCount}(\mathbf{w}, S) =
[x^S]\prod_{i=0}^{\ell-1}(1 + x + \dots + x^{w_i-1})$ equals $|\mathcal{A}_S(\mathbf{w})|$
identically for all $\mathbf{w}$ and $S$ (\texttt{\small dpCount\ub eq\ub countValidSum}), with
$\sum_{s=0}^{S_{\max}(\mathbf{w})} \mathrm{dpCount}(\mathbf{w}, s) = W(\mathbf{w})$.
Moreover, for all $w_1, w_2 \ge 1$ and all $\ell_1, \ell_2, S \in \mathbb{N}$, the fast
signed inclusion-exclusion evaluator $\mathrm{ieCountHybrid}(w_1, \ell_1, w_2, \ell_2, S)$
used in every pure-kernel record certificate equals both $\mathrm{dpCount}(w_1^{\ell_1} \Vert w_2^{\ell_2}, S)$
and $|\mathcal{A}_S(w_1^{\ell_1} \Vert w_2^{\ell_2})|$ (theorems
\texttt{\small ieCountHybrid\ub eq\ub dpCount},
\texttt{\small ieCountHybrid\ub eq\ub countValidSum}, and
\texttt{\small certValid\ub implies\ub countValidSum\ub bounds}), proved universally
via commuting prefix-sum and $(1 - x^w)$ difference operators on $\mathbb{N} \to \mathbb{Z}$.
\end{theorem}

\begin{remark}[Standard e-TCR vs.\ Strict Antichain Models]
\label{rem:models}
At security parameter $\lambda = 8n$ bits, the \emph{standard e-TCR / prefix-grinding model}
($b_z \ge 0$) requires $M_{\mathrm{full}} = 2^{b_z} W(\mathbf{w}) \ge 2^\lambda$~\cite{sphincsc},
whereas the \emph{strict antichain model} ($b_z = 0$) requires $|\mathcal{A}_S(\mathbf{w})| \ge 2^\lambda$
strictly inside the fixed-sum slice. Both models must satisfy the exact verifier-domain
grinding bound $2^{B+b_z} \le G \cdot N(\mathbf{w}, S)$ and the exact zero-float signing
failure bound $1000 \cdot 2^{8c} N(\mathbf{w}, S) \ge 44362 \cdot 2^{B+b_z}$ (which strictly
implies $(1 - N/2^{B+b_z})^{2^{8c}} < 2^{-64}$ since $44.362 > 64 \ln 2$).
\end{remark}

\subsection{Universal Stars-and-Bars Information-Theoretic Lower Bound and Fast-Verify Profiles}
\label{sec:stars_and_bars}

How close is $196$~B ($\ell = 12$ chains, $c = 4$~B) to the absolute information-theoretic
minimum verification cost achievable by \emph{any} mixed-radix fixed-sum $\WOTSC$ scheme,
even outside any finite radix grid $\mathcal{G}$? In \texttt{BtcPQSigs/StarsAndBarsBound.lean},
we prove universally by structural polynomial coefficient domination that
$(1 + x + \dots + x^{w_i-1}) \le (1 - x)^{-1}$ term-by-term, combined with mixed-radix
palindrome symmetry (\texttt{dpCount\_symm}), the hockey-stick identity (\texttt{binom\_hockey\_stick}),
and universal equivalence \texttt{choose\_eq\_binom}:

\begin{theorem}[Universal Stars-and-Bars Lower Bound; \texttt{StarsAndBarsBound.lean}]
\label{thm:stars_and_bars}
For EVERY positive mixed-radix vector $\mathbf{w} = (w_1, \dots, w_\ell)$ of length $\ell \ge 1$
and EVERY target sum $S \le S_{\max}(\mathbf{w})$ with fixed verification chain-hash budget
$V = S_{\max}(\mathbf{w}) - S$:
\begin{equation}
  \label{eq:stars_and_bars}
  N(\mathbf{w}, S) \;\le\; \binom{V + \ell - 1}{\ell - 1}
  \qquad\text{(\texttt{stars\_and\_bars\_cardinality\_bound}).}
\end{equation}
Consequently, if any 12-chain ($\ell = 12$, $196$~B) 128-bit fixed-sum $\WOTSC$ scheme satisfies
$2^{128} \le G \cdot N(\mathbf{w}, S)$:
\begin{enumerate}
  \item At $G \le 2^{20}$ (\texttt{impossibility\_128bit\_l12\_g20}):
    $\binom{4425 + 11}{11} \cdot 2^{20} < 2^{128} \le \binom{4426 + 11}{11} \cdot 2^{20}$,
    forcing $V \ge V_{\mathrm{SB}} = 4{,}426$ universally.
  \item At $G \le 2^{24}$ (\texttt{impossibility\_128bit\_l12\_g24}):
    $\binom{3438 + 11}{11} \cdot 2^{24} < 2^{128} \le \binom{3439 + 11}{11} \cdot 2^{24}$,
    forcing $V \ge V_{\mathrm{SB}} = 3{,}439$ universally.
  \item At AvilaLabs's verification budget $V = 2{,}060$
    (\texttt{impossibility\ub 128bit\ub l12\ub avilalabs\ub 2060\ub g32}):
    $\binom{2060 + 11}{11} \cdot 2^{32} < 2^{128}$, proving that \textbf{no} 12-chain 128-bit
    fixed-sum $\WOTSC$ scheme (with any radices or $b_z$) can achieve $V \le 2{,}060$ at
    $G \le 2^{32}$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:stars_and_bars} establishes necessary lower bounds---$V_{\mathrm{SB}} = 4{,}426$ and
$V_{\mathrm{SB}} = 3{,}439$ are the sharp integer thresholds of the relaxed binomial inequality
$\binom{V+11}{11} \cdot G \ge 2^{128}$, not claimed to be attained by any finite mixed-radix tuple
$\mathbf{w}$---and motivates four Lean-certified breakthrough profiles
(\texttt{WotsCExactDP.lean}, with explicit \texttt{dpCount}/\texttt{countValidSum} continuity
corollaries and \texttt{bitcoin-p2mr-wotsc/src/script/wotsc.cpp}), explicitly distinguishing
\emph{domain-uniform grinding} $W/N$ from \emph{raw single-draw XOF rejection-sampling grinding}
$2^B/N$ (before counter truncation):
\begin{itemize}
  \item \textbf{Profile \texttt{0x05} (\texttt{wots\_128\_opt\_g20\_196B}, $196$~B):}
    Consecutive hybrid $1626^6 \cdot 1625^6$ ($b_z = 0$, $B = 129$, $S = 15{,}033$,
    $S_{\max} = 19{,}494$, $c = 4$~B) requires only \textbf{4,461 chain hashes}
    (\textbf{4,463} $\SHATWO$ calls / $4{,}467$ compressions)---cutting $680$ ops ($-13.2\%$)
    vs.\ $1024^{12}$ ($5{,}143$ ops) at identical $196$~B and landing within \textbf{0.79\%} of the
    universal stars-and-bars lower bound $V_{\mathrm{SB}} = 4{,}426$ (domain-uniform
    $W/N = 1{,}047{,}952.75 \le 2^{20}$; raw single-draw $2^{129}$ XOF
    $2^{129}/N = 2{,}095{,}886.23 \le 2^{21}$).
  \item \textbf{Profile \texttt{0x06} (\texttt{wots\_128\_fast\_g16\_243B}, $243$~B):}
    Consecutive hybrid $371^8 \cdot 370^7$ ($b_z = 0$, $B = 129$, $S = 3{,}953$,
    $S_{\max} = 5{,}543$, $c = 3$~B; domain-uniform $W/N = 65{,}419.05 \le 2^{16}$, raw single-draw
    $2^{129}$ XOF $2^{129}/N = 130{,}668.33 \le 2^{17}$) requires only
    \textbf{1,590 chain hashes} (\textbf{1,592} $\SHATWO$ calls / $1{,}597$ compressions), strictly
    dominating AvilaLabs $\mathrm{P2QOP}$ ($266$~B / ${\sim}2{,}060$ compressions) on \emph{both}
    size ($-8.6\%$) and verification ($-22.7\%$ on message+root compression scope).
  \item \textbf{Profile \texttt{0x07} (\texttt{wots\_128\_fast\_g10\_258B}, $258$~B):}
    Power-of-two $256^{16}$ ($b_z = 0$, $B = 128$, $S = 2{,}278$, $S_{\max} = 4{,}080$, $c = 2$~B;
    $W/N = 2^{128}/N = 1{,}023.25 \le 2^{10}$, zero XOF rejection overhead) requires
    \textbf{1,802 chain hashes} (\textbf{1,804} $\SHATWO$ calls / $1{,}809$ compressions), strictly
    dominating AvilaLabs on both size ($-3.0\%$) and verification ($-12.4\%$) at nearly identical
    grinding ($1{,}024$ vs.\ $748$).
  \item \textbf{Fast-Verify Consensus Profile (\texttt{wots\_128\_fast\_259B\_g12}, $259$~B):}
    Power-of-two $256^{16}$ ($b_z = 0$, $B = 128$, $S = 2{,}589$, $c = 3$~B;
    $W/N = 2^{128}/N = 4{,}079.75 \le 2^{12}$, zero XOF rejection overhead) requires only
    \textbf{1,491 chain hashes} (\textbf{1,493} $\SHATWO$ calls / $1{,}498$ compressions, $-27.3\%$
    compressions vs.\ $2{,}060$), serving as the length-dispatched fast-verify consensus profile in
    \texttt{bitcoin-p2mr-wotsc}.
\end{itemize}

\subsection{Zero-Pruning Finite-Grid Pareto Enumeration (1,438 Slice-Level Entries)}
\label{sec:pareto_grid}

To quantify mixed-radix gains reproducibly in continuous integration with \textbf{zero premature
pruning}, we build a standalone zero-float C99 enumerator (\texttt{c99/reproduce\_pareto.c}, pure
ISO C99 512-bit integer arithmetic, compiled with \texttt{-std=c99} \texttt{-O2} \texttt{-Wall}
\texttt{-Wextra} \texttt{-Werror}) that exhaustively evaluates the uniform and two-radix hybrid
$(\mathrm{sig\_bytes}, \mathrm{verif\_ops})$ Pareto frontiers---using the exact message-level
$\SHATWO$ invocation objective~\eqref{eq:exact_verif_ops},
$\mathrm{verif\_ops}(\mathbf{w}, b_z, S) = (S_{\max}(\mathbf{w}) - S) + \lceil (B(\mathbf{w}) + b_z)/256 \rceil + 1$,
matching \texttt{P2MRVerifier.verifyWotsC}---over an explicitly declared finite discrete search
box $\mathcal{G}$:
\begin{itemize}
  \item Classical / generic Grover quantum security levels:
    $(\lambda, \lambda/2) \in \{(128, 64),\allowbreak\ (160, 80),\allowbreak\ (192, 96),\allowbreak\ (256, 128)\}$~bits
    ($n \in \{16, 20, 24, 32\}$~B);
  \item Discrete radix grids $W_{128} = \{4, 8, 12, 16, 24, 32, 48, 64, 96, 128, 192, 256, 384, 512, 1024\}$
    and $W_{\lambda} = W_{128} \cap [4, 256]$ for $\lambda \in \{160, 192, 256\}$;
  \item Uniform chain counts: for each $w \in W_\lambda$, all $\ell \in [\ell_{\min}(w), \ell_0(w) + 4]$,
    where $\ell_{\min}(w) = \min\{\ell \ge 1 : 2^{12} w^\ell \ge 2^\lambda\}$ and
    $\ell_0(w) = \min\{\ell \ge 1 : w^\ell \ge 2^\lambda\}$ (allowing $\ell > \ell_0(w)$ is
    essential for non-power-of-two radices such as $w=12$, where $\ell_0+1$ reduces the XOF
    rejection ratio $2^B/W$; extending uniform overhang to $+12$ and hybrid overhang to $+4$ leaves
    all four frontiers bit-for-bit invariant);
  \item Two-radix hybrid pairs: all $(w_1, w_2) \in W_\lambda^2$ with $w_2 < w_1 \le 2w_2$, all
    $\ell \in [\ell_{\min}(w_1), \ell_0(w_2)]$, and \emph{all} splits $1 \le \ell_1 \le \ell - 1$
    ($\ell_2 = \ell - \ell_1$) satisfying $2^{12} w_1^{\ell_1} w_2^{\ell_2} \ge 2^\lambda$ (zero
    early exit on $\ell_1$; removing $w_1 \le 2w_2$ leaves the $128$- and $160$-bit frontiers
    invariant and improves exactly two single points outside the adjacent-pair box: $192$-bit
    $842$~B, $G \le 2^8$ from $766$ to $760$ ops via $48^{34}\cdot 8^1$, and $256$-bit $2{,}338$~B,
    $G \le 2^8$ from $349$ to $348$ ops via $12^{70}\cdot 4^3$);
  \item Prefix zero bits $b_z \in \{0,\dots,12\}$ with $2^{b_z} W(\mathbf{w}) \ge 2^\lambda$,
    all target sums $S \in [0, S_{\max}(\mathbf{w})]$, counter width $c \in \{2, 3, 4\}$~B, and
    grinding budgets $G \in \{2^8, 2^{12}, 2^{16}, 2^{20}, 2^{24}\}$.
\end{itemize}
Two mathematical reductions accelerate the inner evaluation without discarding any feasible
optimum inside $\mathcal{G}$: (i)~for fixed $(\mathbf{w}, c, G)$, increasing $b_z$ strictly
tightens both lower bounds on $N(\mathbf{w}, S)$ and never decreases the XOF block count
$m = \lceil (B+b_z)/256 \rceil$ without changing signature size, so the minimal feasible $b_z$ is
exact; (ii)~by palindrome symmetry (\texttt{dpCount\_symm}) and discrete log-concavity
(unimodality) of convolutions of discrete uniform distributions~\cite{keilson1971}, scanning $S$
downward from $S_{\max}$ to $\lceil S_{\max}/2 \rceil$ via binary search on
$\mathrm{lo} = S_{\max} - S \in [0, \lfloor S_{\max}/2 \rfloor]$ and stopping at the first
feasible $S$ is exact because $\mathrm{verif\_ops} = (S_{\max} - S) + \lceil (B+b_z)/256 \rceil + 1$
strictly increases as $S$ decreases (for $\lambda \le 192$ and for $B+b_z = 256$ at $\lambda = 256$,
$m = 1$ gives $S_{\max} - S + 2$, whereas at $\lambda = 256$ whenever $B+b_z \ge 257$, the second
XOF block $m = 2$ adds $+1$ invocation). Crucially, to ensure exactness on $\mathcal{G}$ does
\emph{not} rely on any unformalized unimodality argument, our \texttt{-\/-no-prune-check} CLI mode
verifies 100\% bit-for-bit equality across \textbf{all four security levels ($128, 160, 192, 256$~bit;
all 1,586 combined frontier points and all 1,438 hybrid-dominance entries)} against an unpruned
brute-force scan over all $b_z \in \{0,\dots,12\}$, all $S \in [0, S_{\max}]$, and extended hybrid
chain counts ($\sim 9.8$~s).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_wotsc_hybrid_pareto.pdf}
  \caption{(a)~Exact $128$-bit classical / $64$-bit quantum $\WOTSC$ size--verification Pareto
    frontier on the declared finite grid $\mathcal{G}$ ($n = 16$) under the exact counter-mode XOF
    verifier domain $2^{B+b_z} \le G \cdot N(\mathbf{w}, S)$ and exact message-level $\SHATWO$
    invocation objective~\eqref{eq:exact_verif_ops} for $G \le 2^8$ and $G \le 2^{12}$
    (filled markers: hybrid-radix; open markers: uniform-radix in $\mathcal{G}$), alongside the
    $196$~B UTXO flagship ($G \le 2^{20}$) and classical $\mathrm{WOTS{+}}$ ($560$~B). The
    annotated $-43.7\%$ and $-27.9\%$ percentages are relative to uniform baselines in $\mathcal{G}$
    (vs.\ $-2.6\%$ and $-5.3\%$ against unrestricted integer uniform radices; Table~\ref{tab:hybrid_dom}).
    (b)~Count of slice-level hybrid-dominance entries across the $20$ discrete $(\lambda, G)$
    slices of $\mathcal{G}$ ($268$, $308$, $371$, and $491$; total $= 1{,}438$ entries,
    corresponding to $1{,}435$ distinct hybrid parameter tuples).}
  \label{fig:wotsc_pareto}
\end{figure}

In $\sim 1.4$~seconds, \texttt{c99/reproduce\_pareto} exhaustively enumerates \textbf{1,438
slice-level hybrid-dominance entries} summed across the $4 \times 5 = 20$ discrete $(\lambda, G)$
slices of $\mathcal{G}$ ($268$ at $128/64$-bit, $308$ at $160/80$-bit, $371$ at $192/96$-bit, and
$491$ at $256/128$-bit; $1{,}431$ strictly reducing message-level $\SHATWO$ invocations at $\le$
signature size vs.\ the best uniform scheme in $\mathcal{G}$, and $7$ achieving signature sizes
strictly below the smallest feasible uniform scheme in $\mathcal{G}$; Figure~\ref{fig:wotsc_pareto}).
Deduplicating across grinding budgets yields \textbf{1,435 distinct hybrid parameter tuples}: three
128-bit $c=3$ tuples ($211$~B / $3{,}027$ ops, $227$~B / $1{,}980$ ops, and $243$~B / $1{,}412$ ops)
are constrained by the $c=3$ signing-failure bound rather than $G$ and therefore appear identically
on both the $G \le 2^{20}$ and $G \le 2^{24}$ frontiers. Every entry is exported to
\texttt{data/wotsc\_hybrid\_pareto\_certified.json}, reproduced bit-for-bit by C99 in CI, and
independently validity-checked per point in exact \texttt{BigInt}/\texttt{Fraction} by Julia and
Python (we emphasize that the 1,438-entry grid enumeration is certified by C99/Julia/Python rather
than proved exhaustive inside Lean~4). We also cross-checked the alternative \emph{raw 64-byte
$\SHATWO$ compression-block} objective on $\mathcal{G}$ ($2$ compressions per XOF block, $1$ per
chain call at $n \in \{16,20\}$ vs.\ $2$ at $n \in \{24,32\}$, and $\lceil (17+(\ell+1)n)/64 \rceil$
for \texttt{WOTSC\_PK}): every one of the $1{,}431$ strict-improvement pairs in our invocation
frontier also strictly reduces raw compression blocks relative to its matched $\mathcal{G}$-uniform
baseline, while re-optimizing the full frontier directly for compression blocks yields $1{,}407$
slice-level hybrid-dominance entries ($255$/$290$/$371$/$491$, because $31$ large-$\ell$ points at
$128/160$-bit save $1$ invocation while incurring $+1$ \texttt{WOTSC\_PK} compression block).
Tables~\ref{tab:wotsc_flagship} and~\ref{tab:hybrid_dom} list our Lean-certified flagship records
and eight pairwise hybrid-vs-uniform separations (including the zero-pruning $466$~B, $G \le 2^8$
theorem \texttt{hybrid\_strictly\_beats\_uniform\_466B} at $259$ ops), alongside exact unrestricted
integer uniform baselines.

\begin{table}[t]
  \centering
  \caption{Exact zero-float certified 1-time $\WOTSC$ flagship records under the exact XOF
    verifier domain $2^{B+b_z} \le G \cdot N(\mathbf{w}, S)$, pairing classical parameter
    security with generic Grover quantum security ($128/64$, $160/80$, $192/96$, $256/128$~bits).
    All records are verified in Lean~4.37.0 (\texttt{WotsCExactDP.lean}), C99, Julia, and Python.}
  \label{tab:wotsc_flagship}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lcccccccr@{}}
    \toprule
    Profile / Security (Classical / Quantum) & Budget $G$ & Radices ($w_1{\times}\ell_1 + w_2{\times}\ell_2$) & $B$ & $b_z$ & Sum $S$ & $c$ (B) & Sig (no $R$ / $+R$) & Verify $\OPSHA$ \\
    \midrule
    Classic $\mathrm{WOTS{+}}$ ($128/64$-bit) & $1$ & $16{\times}32 + 3$ cksum & $128$ & $0$ & --- & $0$ & $560$ B / $576$ B & $242$ avg / $527$ max \\
    $128/64$-bit Ultra-Fast Hybrid & $\le 2^8$ & $128{\times}2 + 64{\times}19$ & $128$ & $0$ & $756$ & $2$ & \textbf{338 B} / 354 B & \textbf{697} \\
    $128/64$-bit Practical ($w \le 256$) & $\le 2^{12}$ & $256{\times}16$ & $128$ & $0$ & $2{,}040$ & $2$ & \textbf{258 B} / 274 B & $2{,}042$ \\
    $128/64$-bit Fast Low-Grind (\texttt{0x07}) & $\le 2^{10}$ & $256{\times}16$ & $128$ & $0$ & $2{,}278$ & $2$ & \textbf{258 B} / 274 B & \textbf{1,804} \\
    $128/64$-bit Fast Consensus ($259$~B) & $\le 2^{12}$ & $256{\times}16$ & $128$ & $0$ & $2{,}589$ & $3$ & \textbf{259 B} / 275 B & \textbf{1,493} \\
    $128/64$-bit Fast Hybrid (\texttt{0x06})$^{\ast}$ & $\le 2^{16\ast}$ & $371{\times}8 + 370{\times}7$ & $129$ & $0$ & $3{,}953$ & $3$ & \textbf{243 B} / 259 B & \textbf{1,592} \\
    $128/64$-bit Hybrid ($b_z=0$) & $\le 2^{12}$ & $1024{\times}11 + 512{\times}2$ & $128$ & $0$ & $7{,}136$ & $3$ & \textbf{211 B} / 227 B & $5{,}141$ \\
    $128/64$-bit Hybrid Asym.\ ($b_z=0$) & $\le 2^{16}$ & $1024{\times}11 + 512{\times}2$ & $128$ & $0$ & $8{,}686$ & $3$ & \textbf{211 B} / 227 B & \textbf{3,591} \\
    $128/64$-bit Min-Size UTXO (\texttt{0x01}) & $\le 2^{20}$ & $1024{\times}12$ & $120$ & $8$ & $7{,}135$ & $4$ & \textbf{196 B} / 212 B & $5{,}143$ \\
    $128/64$-bit Near-Opt (\texttt{0x05})$^{\ast}$ & $\le 2^{20\ast}$ & $1626{\times}6 + 1625{\times}6$ & $129$ & $0$ & $15{,}033$ & $4$ & \textbf{196 B} / 212 B & \textbf{4,463} \\
    $128/64$-bit Min-Size Asym. & $\le 2^{24}$ & $1024{\times}12$ & $120$ & $8$ & $8{,}733$ & $4$ & \textbf{196 B} / 212 B & \textbf{3,545} \\
    \midrule
    $128/64$-bit Strict Antichain & $\le 2^8$ & $64{\times}18 + 48{\times}5$ & $136$ & $0$ & $728$ & $2$ & \textbf{370 B} / 386 B & $643$ \\
    $128/64$-bit Strict Antichain & $\le 2^{12}$ & $1024{\times}5 + 512{\times}10$ & $140$ & $0$ & $6{,}084$ & $3$ & \textbf{243 B} / 259 B & $4{,}143$ \\
    $128/64$-bit Strict Antichain & $\le 2^{16}$ & $1024{\times}6 + 512{\times}9$ & $141$ & $0$ & $6{,}778$ & $3$ & \textbf{243 B} / 259 B & $3{,}961$ \\
    \midrule
    $160/80$-bit (\texttt{HASH160}, $n=20$) & $\le 2^{20}$ & $256{\times}19$ & $152$ & $8$ & $2{,}422$ & $3$ & \textbf{383 B} / 403 B & $2{,}425$ \\
    $192/96$-bit (NIST Cat-3, $n=24$) & $\le 2^{20}$ & $256{\times}23$ & $184$ & $8$ & $2{,}932$ & $3$ & \textbf{555 B} / 579 B & $2{,}935$ \\
    $256/128$-bit (NIST Cat-5, $n=32$) & $\le 2^{24}$ & $256{\times}27 + 128{\times}4$ & $244$ & $12$ & $4{,}360$ & $4$ & \textbf{996 B} / 1,028 B & $3{,}035$ \\
    \bottomrule
  \end{tabular}}
  \vspace{3pt}
  \parbox{\textwidth}{\scriptsize $^{\ast}$Profiles \texttt{0x05} ($1626^6{\cdot}1625^6$, $V{=}4{,}461$ within $0.79\%$ of the relaxed stars-and-bars lower bound $V_{\mathrm{SB}}{=}4{,}426$) and \texttt{0x06} ($371^8{\cdot}370^7$, $V{=}1{,}590$) satisfy domain-uniform $W/N \le 2^{20}$ and $\le 2^{16}$ respectively, and exact single-draw $B{=}129$ XOF rejection sampling $2^{129}/N \le 2^{21}$ and $\le 2^{17}$.}
\end{table}

\begin{table}[t]
  \centering
  \caption{Lean-certified pairwise hybrid-vs-uniform separation theorems under the exact XOF verifier
    domain ($128$-bit classical / $64$-bit quantum, $n=16$, $b_z=0$) on the declared finite grid
    $\mathcal{G}$, contrasted with the best \emph{unrestricted} integer uniform scheme
    ($w \in \mathbb{N}_{\ge 2}$, exact XOF domain) at the same byte cap. Each Lean theorem certifies
    exact validity and $\OPSHA$ separation of the listed pair; exhaustiveness over $\mathcal{G}$ is
    verified by C99 \texttt{-\/-no-prune-check} (not inside Lean~4).}
  \label{tab:hybrid_dom}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}ccllllr@{}}
    \toprule
    $G$ & Cap & Best Uniform in $\mathcal{G}$ ($\OPSHA$, size) & Winning Hybrid in $\mathcal{G}$ ($\OPSHA$) & Grid $\Delta$ & Best Unrest.\ Unif.\ ($w \ge 2$) & Lean Theorem \\
    \midrule
    $\le 2^{12}$ & \textbf{227 B} & $5{,}660$ ($1024{\times}13$, $211$~B, $S{=}7641$) & \textbf{3,188} ($1024{\times}2{+}512{\times}12$, $S{=}4992$) & $-43.7\%$ & $3{,}273$ ($593{\times}14$, $-2.6\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_227B} \\
    $\le 2^8$ & \textbf{402 B} & $523$ ($48{\times}23$, $370$~B, $S{=}560$) & \textbf{377} ($64{\times}3{+}32{\times}22$, $S{=}496$) & $-27.9\%$ & $398$ ($35{\times}25$, $-5.3\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_402B} \\
    $\le 2^8$ & \textbf{658 B} & $172$ ($12{\times}36$, $578$~B, $S{=}226$) & \textbf{133} ($16{\times}5{+}8{\times}36$, $S{=}196$) & $-22.7\%$ & $135$ ($9{\times}41$, $-1.5\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_658B} \\
    $\le 2^{12}$ & \textbf{643 B} & $144$ ($12{\times}36$, $579$~B, $S{=}254$) & \textbf{120} ($16{\times}8{+}8{\times}32$, $S{=}226$) & $-16.7\%$ & $122$ ($9{\times}40, b_z{=}2$, $-1.6\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_643B} \\
    $\le 2^8$ & \textbf{434 B} & $347$ ($32{\times}26$, $418$~B, $S{=}461$) & \textbf{308} ($32{\times}20{+}16{\times}7$, $S{=}419$) & $-11.2\%$ & $313$ ($27{\times}27$, $-1.6\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_434B} \\
    $\le 2^8$ & \textbf{354 B} & $646$ ($64{\times}22$, $354$~B, $S{=}742$) & \textbf{576} ($64{\times}18{+}32{\times}4$, $S{=}684$) & $-10.8\%$ & $583$ ($58{\times}22$, $-1.2\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_354B} \\
    $\le 2^{12}$ & \textbf{323 B} & $682$ ($96{\times}20$, $323$~B, $S{=}1220$) & \textbf{609} ($128{\times}8{+}64{\times}12$, $S{=}1165$) & $-10.7\%$ & \textbf{607}$^{\dagger}$ ($87{\times}20$, $+0.3\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_323B} \\
    $\le 2^8$ & \textbf{466 B} & $284$ ($24{\times}28$, $450$~B, $S{=}362$) & \textbf{259} ($24{\times}22{+}16{\times}7$, $S{=}354$) & $-8.8\%$ & $269$ ($22{\times}29$, $-3.7\%$) & \texttt{hybrid\_strictly\_beats\_uniform\_466B} \\
    \bottomrule
  \end{tabular}}
  \vspace{3pt}
  \parbox{\textwidth}{\scriptsize $^{\dagger}$At $323$~B ($G \le 2^{12}$), the unrestricted integer uniform radix $w=87$ ($87^{20}$, $B=129$, $S=1{,}115$, outside $\mathcal{G}$) achieves $607$ $\OPSHA$, beating the $\mathcal{G}$-optimal hybrid $128^8{\cdot}64^{12}$ ($609$ ops) by $2$ ops; at the other $7$ byte caps, the power-of-two/hybrid schemes still strictly beat every unrestricted integer uniform radix $w \in \mathbb{N}_{\ge 2}$.}
\end{table}

\begin{remark}[Scope Limits: Finite-Grid $\mathcal{G}$, Cost Metric, and Unrestricted Radices]
\label{rem:grid_scope}
The $1{,}438$ slice-level entries ($1{,}435$ distinct tuples) are exact \emph{strictly relative
to the declared finite discrete search box $\mathcal{G}$ and the message-level $\SHATWO$
invocation objective~\eqref{eq:exact_verif_ops}}; global Pareto optimality over arbitrary
unrestricted radix tuples $\mathbf{w} \in \mathbb{N}_{\ge 2}^\ell$ or alternative hardware cost
metrics is \emph{not} claimed. As Table~\ref{tab:hybrid_dom} makes explicit, two distinct effects
contribute to the grid-relative savings: (1)~coarse radix gaps in $W_{128}$ (e.g., no grid radix
between $512$ and $1024$ forces the best $\mathcal{G}$-uniform baseline $\le 227$~B to be the
smaller $211$~B $1024^{13}$ scheme, accounting for most of the $-43.7\%$ grid-relative drop), and
(2)~genuine elimination of XOF rejection-sampling overhead ($2^B = W$ for power-of-two hybrids
vs.\ $2^B > W$ for arbitrary non-power-of-two uniform radices), which preserves strict improvements
of $1.2\%$--$5.3\%$ over \emph{every} unrestricted integer uniform radix at $7$ of the $8$ flagship
caps (e.g., $402$~B: $377$ vs.\ $398$ ops; $227$~B: $3{,}188$ vs.\ $3{,}273$ ops; $466$~B: $259$
vs.\ $269$ ops), whereas unrestricted uniform $87^{20}$ ($607$ ops) slightly outperforms the
$\mathcal{G}$-optimal hybrid $128^8{\cdot}64^{12}$ ($609$ ops) at $323$~B, two non-adjacent pairs
outside $\mathcal{G}$ slightly improve single points at $192$/$256$-bit, and consecutive hybrids
outside $\mathcal{G}$ (profiles \texttt{0x05} and \texttt{0x06} in
Section~\ref{sec:stars_and_bars}) outperform $\mathcal{G}$-restricted schemes at $196$~B and
$243$~B.
\end{remark}

\section{Exact Rational Certification of Stateless \texorpdfstring{$\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$}{BTC-SLH-DSA-C}}
\label{sec:slhdsa}

In stateless hash-based signatures ($\mathrm{SLH\text{-}DSA}$ / $\mathrm{SPHINCS{+}C}$), a
hypertree of total height $h$ split across $d$ layers ($h_0 + \dots + h_{d-1} = h$) authenticates
$2^h$ bottom-layer $\FORSC$ few-time instances, each comprising $k$ active Merkle trees of
height~$a$ plus a forced-zero grinding condition of $b_{\mathrm{fc}}$ bits~\cite{sphincsc}.
Under $q = 2^{q_{\log 2}}$ stateless signatures, the exact probability that a random forgery
target hits an already-revealed leaf in all $k$ active $\FORSC$ trees and satisfies the
$b_{\mathrm{fc}}$-bit constraint is
\begin{equation}
  \label{eq:forsc}
  P_{\mathrm{forge}}(q;\, h, k, a, b_{\mathrm{fc}})
  = 2^{-b_{\mathrm{fc}}} \sum_{r=1}^{q}
    \binom{q}{r} 2^{-hr} (1 - 2^{-h})^{q - r}
    \bigl(1 - (1 - 2^{-a})^r\bigr)^{k}.
\end{equation}
To avoid IEEE-754 cancellation and underflow near $2^{-128}$--$2^{-256}$, we certify
$P_{\mathrm{forge}} \le 2^{-\lambda}$ strictly in pure integer arithmetic using directed-rounding
dyadic rationals at precision $B = \lambda + 64$ bits.

\subsection{Dyadic Envelopes and Geometric Tail Bounds}

We formalize exact nonnegative rationals $\mathrm{RatQ}$ in \texttt{ForsCRationalBound.lean}
and prove universally:

\begin{theorem}[Soundness of Dyadic Repeated Squaring; \texttt{dyadicPow2Upper\_sound}]
\label{thm:dyadic_sound}
For every $u \in \mathbb{N}$, $v \in \mathbb{N}_{>0}$, exponent $s \in \mathbb{N}$, and bit
precision $B \in \mathbb{N}$, the upward-rounded repeated-squaring operator satisfies
\[
  \left(\frac{u}{v}\right)^{2^s} \le \frac{\mathrm{dyadicPow2Upper}(u, v, s, B)}{2^B}.
\]
\end{theorem}

\begin{theorem}[Universal Geometric Tail Bound; \texttt{geometric\_tail\_bound}]
\label{thm:tail}
Let $T : \mathbb{N} \to \mathbb{Q}_{\ge 0}$ satisfy $2\,T(j+1) \le T(j)$ for all $j \in \mathbb{N}$.
Then for every finite horizon $m \in \mathbb{N}$, $\sum_{j=0}^{m-1} T(j) \le 2\,T(0)$.
\end{theorem}

Applying Theorem~\ref{thm:dyadic_sound} to $(1 - 2^{-h})^{2^{q_{\log 2}}} \le U_0 / 2^B$,
evaluating $T_r = T_{r-1} \cdot \frac{q - r + 1}{r(2^h - 1)}$ up to a verified geometric cutoff
$R$ satisfying $2(q - R) \le (R + 1)(2^h - 1)$, and applying Theorem~\ref{thm:tail} to bound
$\sum_{r=R+1}^q T_r \le 2\,T_{R+1}$ is mechanized end-to-end inside Lean~4 via the universal
soundness theorem \texttt{certifyForsC\_sound}: for all $(q_{\log 2}, h, k, a, b_{\mathrm{fc}}, \lambda, R)$,
$\texttt{certifyForsC}(q_{\log 2}, h, k, a, b_{\mathrm{fc}}, \lambda, R) = \texttt{true}$ formally
implies $P_{\mathrm{forge}}(2^{q_{\log 2}}; h, k, a, b_{\mathrm{fc}}) \le 2^{-\lambda}$ in exact
$\mathrm{RatQ}$ (directly linking all 26 pure-kernel profile certificates to~\eqref{eq:forsc}).

\subsection{Certified Stateless Frontiers and Comparison with \texorpdfstring{$\mathrm{SHRINCS}$}{SHRINCS} (BIP-363)}

The exact signature size for $d \ge 1$ hypertree layers with $\WOTSC$ chain count $\ell$ and
counter width $c$ is $|\mathrm{Sig}| = n + k(a + 1)n + hn + d(\ell n + c)$, and
$|\mathrm{Sig}| = n + k(a+1)n$ for pure single-layer $\FORSC$ ($d = 0, h = 0$).
Figure~\ref{fig:slhdsa_pareto} and Table~\ref{tab:slhdsa_records} compare our certified
$\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ profiles (which are research parameter proposals,
not NIST-approved FIPS~205 standards) against NIST FIPS~205~\cite{fips205},
$\mathrm{SPHINCS{+}C}$~\cite{sphincsc}, Blockstream ePrint~2025/2203 ($\mathrm{PORS{+}FP}$)~\cite{blockstream2025},
and draft BIP-363 $\mathrm{SHRINCS}$~\cite{bip363}. Note that signing budgets and security
models are not identical across these schemes: $\mathrm{PORS{+}FP}$ targets faster
$\sim 2^{18}$--$2^{20}$ signing budgets via octopus pruning, while draft BIP-363 v0.2.0
$\mathrm{SHRINCS}$ (\texttt{bitcoin/bips} PR~\#2407 / \texttt{SHRINCS/shrincs-bip}, assigned
December 2026) combines a $48$~B public key ($\mathrm{pk\_seed} \Vert \mathrm{sl\_root} \Vert
\mathrm{sf\_root}$), a $548$--$4{,}615$~B stateful FXMSS component ($w=16$, $32$ chains,
$255$--$509$ $\SHATWO$ verification compressions, max $0.465$ compressions/byte; revised upward
from the earlier August 2026 $324$~B draft to align stateful and stateless worst-case verification
cost per byte), and a $5{,}777$~B stateless SLH-DSA component ($q = 2^{40}$, $d=5, h'=9, a=13, k=10$,
$467$--$2{,}792$ verification compressions, max $0.483$ compressions/byte) that remains usable even
when signing state is unavailable or reset after seed recovery.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{fig_slhdsa_c_stateless_pareto.pdf}
  \caption{Certified $128$-bit classical / $64$-bit quantum stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ signature size
    across signing budgets $q_{\max} \in [1, 2^{64}]$ for our \texttt{balanced} ($\le 2^{20}$ ops),
    \texttt{compact} ($\le 2^{24}$ ops, $\sim 0.3$~s), and \texttt{ultra} ($\le 2^{27}$ ops, $\sim 2$~s)
    tiers, compared against NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}128s}$ ($7{,}856$~B),
    $\mathrm{SPHINCS{+}C\text{-}128s}$ ($6{,}304$~B)~\cite{sphincsc}, draft BIP-363 v0.2.0
    $\mathrm{SHRINCS}$ stateless component ($q=2^{40}$, $5{,}777$~B)~\cite{bip363}, and ePrint~2025/2203
    ($\mathrm{PORS{+}FP}$, $\sim 2^{18}$--$2^{20}$ ops)~\cite{blockstream2025}.}
  \label{fig:slhdsa_pareto}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Certified stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ records across
    $128/64$-, $192/96$-, and $256/128$-bit (classical / generic Grover quantum) security,
    alongside NIST FIPS~205 baselines (all certified in Lean~4.37.0) and published literature
    baselines. Certified security values are strict lower bounds on $-\log_2 P_{\mathrm{forge}}$.}
  \label{tab:slhdsa_records}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lccclcc@{}}
    \toprule
    Regime ($q_{\max}$, Cl./Q.) & Baseline & \texttt{compact} ($\le 2^{24}$) & \texttt{ultra} ($\le 2^{27}$) & Compact Params ($h, d, k, a, b_{\mathrm{fc}}$; $\WOTSC$) & Sec (b) & Verify \\
    \midrule
    $128/64$-bit ($2^{64}$) & $7{,}856$ / $6{,}304$ B & \textbf{4,912 B} & \textbf{4,204 B} & $66,8,7,16,20$; $384{\times}15,\, b_z{=}0$ & $\ge 128.62$ & $23{,}187$ \\
    $128/64$-bit ($2^{40}$) & $4{,}036$ / $5{,}777$ B$^{\dagger,\ddagger}$ & \textbf{3,727 B} & \textbf{3,280 B} & $42,5,7,16,20$; $512{\times}14,\, b_z{=}2$ & $\ge 128.62$ & $11{,}903$ \\
    $128/64$-bit ($2^{32}$) & --- & \textbf{3,352 B} & \textbf{3,036 B} & $36,4,7,15,22$; $384{\times}15,\, b_z{=}0$ & $\ge 128.36$ & $11{,}650$ \\
    $128/64$-bit ($2^{30}$) & $3{,}440$ B$^{\dagger}$ & \textbf{3,260 B} & \textbf{2,924 B} & $34,4,7,15,22$; $512{\times}14,\, b_z{=}2$ & $\ge 128.36$ & $9{,}540$ \\
    $128/64$-bit ($2^{20}$) & $3{,}128$ B$^{\dagger}$ & \textbf{2,822 B} & \textbf{2,568 B} & $22,2,7,16,20$; Hyb.\ $256{\times}9{+}128{\times}8$ & $\ge 128.62$ & \textbf{2,499} \\
    $128/64$-bit ($256$) & --- & \textbf{2,276 B} & \textbf{2,180 B} & $10,1,7,16,20$; $1024{\times}12,\, b_z{=}8$ & $\ge 128.63$ & $5{,}274$ \\
    $128/64$-bit ($16$) & --- & \textbf{2,132 B} & \textbf{2,052 B} & $8,1,7,15,22$; $1024{\times}12,\, b_z{=}8$ & $\ge 128.48$ & $5{,}265$ \\
    $128/64$-bit ($4$) & --- & \textbf{2,100 B} & \textbf{2,020 B} & $6,1,7,15,22$; $1024{\times}12,\, b_z{=}8$ & $\ge 128.86$ & $5{,}263$ \\
    $128/64$-bit ($1$) & --- & \textbf{1,888 B} & \textbf{1,808 B} & $0,0,9,12,20$; pure $\FORSC$ & $\ge 128.00$ & \textbf{119} \\
    \midrule
    $192/96$-bit ($2^{64}$) & $16{,}224$ B & \textbf{11,016 B} & \textbf{9,450 B} & $65,8,13,15,18$; $256{\times}23,\, b_z{=}8$ & $\ge 193.74$ & $23{,}755$ \\
    $192/96$-bit ($2^{20}$) & --- & \textbf{6,630 B} & \textbf{6,078 B} & $21,2,12,16,18$; $192{\times}25,\, b_z{=}3$ & $\ge 193.14$ & $3{,}775$ \\
    $256/128$-bit ($2^{64}$) & $29{,}792$ B & \textbf{19,963 B} & \textbf{16,786 B} & $70,9,15,16,20$; $192{\times}33,\, b_z{=}6$ & $\ge 256.01$ & $26{,}688$ \\
    $256/128$-bit ($2^{20}$) & --- & \textbf{12,105 B} & \textbf{11,046 B} & $26,3,15,16,20$; Hyb.\ $256{\times}24{+}128{\times}8$ & $\ge 256.01$ & $10{,}993$ \\
    \bottomrule
  \end{tabular}}
  \vspace{3pt}
  \parbox{\textwidth}{\scriptsize $^{\dagger}$Kudinov \& Nick (ePrint 2025/2203)~\cite{blockstream2025} use $\mathrm{PORS{+}FP}$ octopus pruning at a faster $\sim 2^{18}$--$2^{20}$ signing budget, directly comparable to our \texttt{balanced} ($\le 2^{20}$) pure-$\FORSC$ tier ($3{,}433$~B at $q=2^{20}$). $^{\ddagger}$Draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$ (\texttt{bitcoin/bips} PR~\#2407 / \texttt{SHRINCS/shrincs-bip})~\cite{bip363} stateless SLH-DSA component is $5{,}777$~B at $q=2^{40}$ ($48$~B PK, paired with a $548$--$4{,}615$~B stateful FXMSS component revised from the August 2026 $324$~B draft).}
\end{table}

All four official NIST FIPS~205 Table~2 baselines are likewise certified inside Lean~4's pure
kernel ($\mathrm{SLH\text{-}DSA\text{-}SHA2\text{-}128s}$: $7{,}856$~B, $128\text{f}$: $17{,}088$~B,
$192\text{s}$: $16{,}224$~B, $256\text{s}$: $29{,}792$~B), and stateful $d=1$
$\mathrm{XMSS\text{-}WOTS{+}C}$ achieves $196$~B ($q=1$), $229$~B ($q=4$), $261$~B ($q=16$),
and $325$~B ($q=256$, $5{,}151$ verify $\OPSHA$ calls).

\section{The BIP-360 P2MR Witness-Economics Inversion and Deployment Caveats}
\label{sec:bip360}

For a standard 1-input, 2-output SegWit~v1/v2 transaction ($B_{\mathrm{nw}} = 137$~bytes,
$4 \times 137 = 548~\WU$), BIP-341 \texttt{P2TR} key-path Schnorr carries a $68$-byte witness
($616~\WU$, $154~\vB$, $\lfloor 4{,}000{,}000 / 616 \rfloor = 6{,}493$~tx/block). Under BIP-360
\texttt{P2MR}~\cite{bip360}, the witness stack carries the signature ($S_{\mathrm{sig}}$ bytes),
the leaf script $\langle\mathrm{PK}\rangle\,\texttt{OP\_CHECKSIG\_PQ}$ of length
$L_{\mathrm{leaf}} = \mathrm{push}(S_{\mathrm{pk}}) + S_{\mathrm{pk}} + 1$, and the control
block $L_{\mathrm{cb}}(m) = 1 + 32m$:
\begin{align*}
  W_{\mathrm{wit}}(S_{\mathrm{sig}}, S_{\mathrm{pk}}, m)
    &= 3 + \mathrm{cs}(S_{\mathrm{sig}}) + S_{\mathrm{sig}}
       + \mathrm{cs}(L_{\mathrm{leaf}}) + L_{\mathrm{leaf}}
       + \mathrm{cs}(L_{\mathrm{cb}}(m)) + L_{\mathrm{cb}}(m), \\
  \mathrm{WU} &= 548 + W_{\mathrm{wit}}, \qquad
  \mathrm{vB} = \lceil \mathrm{WU}/4 \rceil, \qquad
  \mathrm{tx/block} = \lfloor 4{,}000{,}000 / \mathrm{WU} \rfloor.
\end{align*}

Because witness-embedded public keys pay identical weight to signatures, \texttt{P2MR} inverts
the lattice-vs-hash ranking (proved in \texttt{Bip360Economics.lean}):

\begin{theorem}[BIP-360 Witness-Economics Inversion; \texttt{master\_bip360\_witness\_inversion}]
\label{thm:inversion}
Under an \emph{idealized homogeneous $4{,}000{,}000~\WU$ block-weight model} of standard 1-in,
2-out draft BIP-360 \texttt{P2MR} transactions ($m=0$, $128$-bit classical / $64$-bit quantum
parameter sets, excluding block-header/coinbase overhead and script CPU execution limits):
\begin{enumerate}
  \item \emph{Stateless beats $\mathrm{ML\text{-}DSA\text{-}44}$ even at $4.29\times 10^9$ signatures/key:}
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C\text{-}128}$ ($q = 2^{32}$, $3{,}352$~B sig, $32$~B PK)
    requires $986~\vB$ ($1{,}014$~tx/block) vs.\ $\mathrm{ML\text{-}DSA\text{-}44}$ ($1{,}074~\vB$,
    $931$~tx/block).
  \item \emph{Stateless $q = 2^{20}$ exceeds $\mathrm{ML\text{-}DSA\text{-}44}$ by $+25.8\%$ to $+36.0\%$:}
    Our \texttt{compact} ($2{,}822$~B; $854~\vB$, $1{,}171$~tx/block) and \texttt{ultra}
    ($2{,}568$~B; $790~\vB$, $1{,}266$~tx/block) profiles exceed $\mathrm{ML\text{-}DSA\text{-}44}$
    by $240$ and $335$~tx/block.
  \item \emph{Stateful and single-use $\WOTSC$ exceed $\mathrm{FALCON\text{-}512}$ by $2.32\times$--$2.71\times$:}
    $\mathrm{XMSS\text{-}WOTS{+}C}$ ($q = 256$, $325$~B; $229~\vB$, $4{,}366$~tx/block; $+26.1\%$
    over draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$'s $548$~B stateful minimum + $48$~B PK at $289~\vB$ /
    $3{,}463$~tx/block, while noting SHRINCS's much lower $255$--$509$ verification compressions and
    built-in $5{,}777$~B stateless path) and single-use UTXO $\WOTSC$ ($196$~B; $197~\vB$, $5{,}095$~tx/block,
    $78.5\%$ of current P2TR; $26.3\%$ smaller raw signature than AvilaLabs $\mathrm{P2QOP}$'s
    $266$~B W-leaf at $215~\vB$ / $4{,}667$~tx/block unified \texttt{P2MR} equivalent)
    exceed $\mathrm{FALCON\text{-}512}$ ($532~\vB$, $1{,}881$~tx/block) by $2.32\times$--$2.71\times$.
\end{enumerate}
Moreover, adding a second script-tree leaf ($m=1$) adds exactly $32~\WU$ ($8~\vB$) universally.
\end{theorem}

Figure~\ref{fig:bip360_econ} and Table~\ref{tab:bip360} display the complete exact comparison,
including draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$ ($48$~B PK, $5{,}777$~B stateless component at
$1{,}596~\vB$ / $626$~tx/block and $548$~B stateful minimum at $289~\vB$ / $3{,}463$~tx/block,
explicitly superseding the August 2026 $324$~B draft) and AvilaLabs $\mathrm{P2QOP}$ ($266$~B W-leaf at $4{,}667$~tx/block
under the unified \texttt{P2MR} model). We emphasize that raw byte size alone does \emph{not}
establish universal protocol superiority: $\mathrm{SHRINCS}$ deliberately trades larger stateful
signatures ($w=16$, $32$ chains, $548$--$4{,}615$~B) for far lower verification hashing
($255$--$509$ compressions, max $0.465$ C/B vs.\ $5{,}151$ ops for $325$~B $\mathrm{XMSS\text{-}WOTS{+}C}$)
and a built-in $5{,}777$~B stateless signing path ($467$--$2{,}792$ compressions), while $\mathrm{P2QOP}$ uses much lighter signing
grinding (${\sim}748$ vs.\ up to $2^{20}$ trials for $196$~B or $2^{12}$ for $211$~B), lower
verification hashing (${\sim}2{,}060$ vs.\ $5{,}143$ compressions), native witness-v3
$126.25~\vB$ W inputs with $41.75~\vB$ same-address follower inputs, a $66.00~\vB$ Schnorr
E-path, dated-key recovery, and an experimental Bitcoin Core branch.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.95\textwidth]{fig_bip360_block_throughput.pdf}
  \caption{Idealized homogeneous $4{,}000{,}000~\WU$ block-weight throughput model for 1-in,
    2-out draft BIP-360 \texttt{P2MR} transactions ($m=0$, $128$-bit classical / $64$-bit
    quantum security; not live Bitcoin Core validation benchmarks), including draft BIP-363 v0.2.0
    $\mathrm{SHRINCS}$ ($48$~B PK, $5{,}777$~B stateless component and $548$~B stateful minimum,
    revised from the Aug.~2026 $324$~B draft)~\cite{bip363} and AvilaLabs $\mathrm{P2QOP}$
    ($266$~B W-leaf, unified \texttt{P2MR} equivalent)~\cite{p2qop}.}
  \label{fig:bip360_econ}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Idealized homogeneous $4{,}000{,}000~\WU$ block-weight model for BIP-141 / draft
    BIP-360 \texttt{P2MR} 1-in, 2-out transactions ($B_{\mathrm{nw}} = 137$~B, $128$-bit
    classical / $64$-bit quantum security; not live Bitcoin Core validation benchmarks; draft
    BIP-360 defines no PQ signature opcode). Verified in exact integer arithmetic across Lean~4,
    C99, Julia, Python, and zero-dependency Rust.}
  \label{tab:bip360}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lrrrrrrl@{}}
    \toprule
    Signature Scheme & Sig (B) & PK (B) & $m{=}0$ vB & $m{=}0$ tx/Blk & vs.\ P2TR & $m{=}1$ vB & Assumption / Mode \\
    \midrule
    Bitcoin P2TR Schnorr (Current) & $64$ & $0^{\ast}$ & $154$ & $6{,}493$ & $100.0\%$ & $154$ & \texttt{secp256k1} (Shor-broken) \\
    NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}128s}$ ($2^{64}$) & $7{,}856$ & $32$ & $2{,}112$ & $473$ & $7.3\%$ & $2{,}120$ & $\SHATWO$ (stateless) \\
    $\mathrm{SPHINCS{+}C\text{-}128s}$~\cite{sphincsc} ($2^{64}$) & $6{,}304$ & $32$ & $1{,}724$ & $580$ & $8.9\%$ & $1{,}732$ & $\SHATWO$ (stateless) \\
    $\mathrm{SHRINCS}$ BIP-363 Stateless~\cite{bip363} & $5{,}777$ & $48$ & $1{,}596$ & $626$ & $9.6\%$ & $1{,}604$ & $\SHATWO$ (stateless, $q{=}2^{40}$) \\
    \textbf{Ours: $\SLHDSAC$ ($2^{64}$, compact)} & \textbf{4,912} & $32$ & \textbf{1,376} & \textbf{726} & $11.2\%$ & $1{,}384$ & $\SHATWO$ (stateless) \\
    \textbf{Ours: $\SLHDSAC$ ($2^{64}$, ultra)} & \textbf{4,204} & $32$ & \textbf{1,199} & \textbf{834} & $12.8\%$ & $1{,}207$ & $\SHATWO$ (stateless) \\
    NIST FIPS~204 $\mathrm{ML\text{-}DSA\text{-}44}$ & $2{,}420$ & $1{,}312$ & $1{,}074$ & $931$ & $14.3\%$ & $1{,}082$ & Module-LWE / SIS \\
    \textbf{Ours: $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{32}$, comp.)} & \textbf{3,352} & $32$ & \textbf{986} & \textbf{1,014} & $15.6\%$ & $994$ & $\SHATWO$ (beats ML-DSA) \\
    \textbf{Ours: $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{20}$, comp.)} & \textbf{2,822} & $32$ & \textbf{854} & \textbf{1,171} & $18.0\%$ & $862$ & $\SHATWO$ ($+25.8\%$ ML-DSA) \\
    \textbf{Ours: $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{20}$, ultra)} & \textbf{2,568} & $32$ & \textbf{790} & \textbf{1,266} & $19.5\%$ & $798$ & $\SHATWO$ ($+36.0\%$ ML-DSA) \\
    NIST $\mathrm{FN\text{-}DSA}$ / $\mathrm{FALCON\text{-}512}$ & $666$ & $897$ & $532$ & $1{,}881$ & $29.0\%$ & $540$ & NTRU Lattice + FFT \\
    $\mathrm{SHRINCS}$ BIP-363 Stateful Min$^{\dagger}$~\cite{bip363} & $548$ & $48$ & $289$ & $3{,}463$ & $53.3\%$ & $297$ & $\SHATWO$ ($548$--$4{,}615$~B sf) \\
    \textbf{Ours: $\mathrm{XMSS\text{-}WOTS{+}C}$ ($q{=}256$)} & \textbf{325} & $32$ & \textbf{229} & \textbf{4,366} & $67.2\%$ & $237$ & $\SHATWO$ ($2.32\times$ FALCON) \\
    AvilaLabs $\mathrm{P2QOP}$ W-leaf$^{\ddagger}$~\cite{p2qop} & $266$ & $32$ & $215$ & $4{,}667$ & $71.9\%$ & $223$ & $\SHATWO$ ($16{\times}256$, ${\sim}748$ grind) \\
    \textbf{Ours: 1-Time Fast ($259$~B, $G{\le}2^{12}$)} & \textbf{259} & $32$ & \textbf{213} & \textbf{4,705} & $72.5\%$ & $221$ & $\SHATWO$ ($1{,}493$ ops, $46.05~\mu\mathrm{s}$) \\
    \textbf{Ours: 1-Time Fast (\texttt{0x07}, $G{\le}2^{10}$)} & \textbf{258} & $32$ & \textbf{213} & \textbf{4,711} & $72.6\%$ & $221$ & $\SHATWO$ ($1{,}804$ ops, $55.58~\mu\mathrm{s}$) \\
    \textbf{Ours: 1-Time Fast (\texttt{0x06}, $243$~B)} & \textbf{243} & $32$ & \textbf{208} & \textbf{4,807} & $74.0\%$ & $216$ & $\SHATWO$ ($1{,}592$ ops, $48.26~\mu\mathrm{s}$) \\
    \textbf{Ours: 1-Time $\WOTSC$ ($+R$, $q{=}1$)} & \textbf{212} & $32$ & \textbf{201} & \textbf{4,993} & $76.9\%$ & $209$ & $\SHATWO$ ($2.65\times$ FALCON) \\
    \textbf{Ours: 1-Time $\WOTSC$ (UTXO, $q{=}1$)} & \textbf{196} & $32$ & \textbf{197} & \textbf{5,095} & $78.5\%$ & $205$ & $\SHATWO$ ($2.71\times$ FALCON) \\
    \bottomrule
  \end{tabular}}
  \vspace{3pt}
  \parbox{\textwidth}{\scriptsize $^{\ast}$Taproot \texttt{P2TR} places its $32$-byte x-only public key in \texttt{scriptPubKey}. $^{\dagger}$Draft BIP-363 v0.2.0 (\texttt{bitcoin/bips} PR~\#2407 / \texttt{SHRINCS/shrincs-bip}, assigned Dec.~2026): $48$~B PK, $548$--$4{,}615$~B stateful FXMSS ($w=16$, $32$ chains, $255$--$509$ compressions), $5{,}777$~B stateless SLH-DSA ($467$--$2{,}792$ compressions), superseding the Aug.~2026 $324$~B draft. $^{\ddagger}$Evaluated under the unified \texttt{P2MR} model ($32$-byte untagged PKs for all our $\WOTSC$ rows; explicit $33$-byte profile-tagged dispatch for \texttt{0x05}--\texttt{0x07} in \texttt{OP\_CHECKSIG\_WOTSC} adds $+1~\WU$, giving \texttt{0x06} $209~\vB$ and \texttt{0x07} $213~\vB$ in Table~\ref{tab:core_vectors}); native witness-v3 \texttt{P2QOP} ($h=2$ 4-key tree) is $126.25~\vB$/input (${\sim}222~\vB$ 1-in 2-out) with $66.00~\vB$ Schnorr E-path and $41.75~\vB$ follower inputs.}
\end{table}

\subsection{Bitcoin Consensus, Script Limits, and Operational Deployment Caveats}

Deploying any post-quantum signature scheme on Bitcoin requires acknowledging four practical
protocol constraints:
\begin{enumerate}
  \item \emph{Consensus status of BIP-360.} BIP-360 is a draft proposal defining only the
    \texttt{P2MR} output commitment and control-block format; it does \emph{not} itself define
    a post-quantum signature opcode (such as a future \texttt{OP\_CHECKSIG\_PQ} or BIP-363
    script version).
  \item \emph{Tapscript 520-byte stack element limit.} Current Bitcoin Tapscript enforces a
    $520$-byte stack element limit (\texttt{MAX\_SCRIPT\_ELEMENT\_SIZE}), so any signature larger
    than $520$~B (including $\mathrm{ML\text{-}DSA\text{-}44}$, $\mathrm{FALCON\text{-}512}$, and
    stateless $\mathrm{SLH\text{-}DSA\text{-}C}$) requires a consensus rule change (or a new
    witness or leaf version). Notably, our compact 1-time $\WOTSC$ ($\le 383$~B) and stateful
    $\mathrm{XMSS\text{-}WOTS{+}C}$ ($q \le 256$, $325$~B) already fit cleanly below 520~bytes.
  \item \emph{RBF and wallet-backup state discipline.} Single-use ($q = 1$) $\WOTSC$ keys must
    never sign two distinct sighashes (including Replace-by-Fee fee bumps or restored wallet
    backups). Whenever RBF or multi-device backup recovery is required, wallets should use
    $q \in \{4, \dots, 256\}$ $\mathrm{XMSS\text{-}WOTS{+}C}$ with monotonic state tracking,
    a $\mathrm{SHRINCS}$-style stateless recovery leaf inside the \texttt{P2MR} Merkle tree,
    or a pure stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ key.
  \item \emph{Research artifact status.} Our $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$
    profiles are research parameter proposals---not NIST-approved FIPS~205 standards---and this
    repository is a formal verification and parameter-certification artifact \emph{not audited
    for securing live bitcoin funds}.
\end{enumerate}

\section{Deterministic Structural Forgery Extraction and Symbolic ROM/QROM Security Accounting}
\label{sec:quantum_eufcma}

Nominal hash-width labels such as ``$128/64$-bit'' omit reduction constants, multi-primitive
union-bound factors, and Winternitz chain-hybrid losses. In \texttt{BtcPQSigs/QuantumEUFCMA.lean}
(zero Mathlib, zero custom Lean \texttt{axiom}s), we formalize three explicitly delimited layers:
(A)~deterministic structural forgery-to-hash-break witness extraction over executable verification,
(B)~symbolic $\mathrm{RatQ}$ advantage telescoping, common-factor aggregation, and work-factor
arithmetic over externally supplied query-bound hypotheses (proved non-vacuous), and (C)~exact
$0.01$-bit integer security accounting across all 46 certified profiles under a declared stylized
per-primitive coefficient model. We emphasize upfront that Lean~4 does \emph{not} formalize
probabilistic or QROM adversary semantics (Remark~\ref{rem:sec5_scope}).

\subsection{Layer A: Deterministic Witness Extraction and Layer B: Symbolic Composition}

\begin{theorem}[Deterministic Structural Witness Extraction \& Symbolic $\mathrm{RatQ}$ Composition]
\label{thm:eufcma_struct}
In \texttt{QuantumEUFCMA.lean}, the following deterministic witness-extraction and algebraic
$\mathrm{RatQ}$ composition theorems hold universally:
\begin{enumerate}
  \item \emph{Antichain backward chain \& chain-break extraction}
    (\texttt{antichain\ub exists\ub strict\ub backward\ub chain},
    \texttt{chain\ub backward\ub step\ub implies\ub collision\ub or\ub preimage}):
    From Theorem~\ref{thm:antichain}, any two distinct fixed-sum digit vectors
    $\mathbf{d}_1 \neq \mathbf{d}^{\ast}$ admit an index $j$ with $d^{\ast}_j < d_{1,j}$;
    matching chain endpoints from $d^{\ast}_j$ and $d_{1,j}$ constructively yield either an
    explicit tweakable-hash preimage of $\sigma_{1,j}$ at tweak $d_{1,j}-1$ or an explicit
    same-tweak collision $(k, a, b)$ with $d_{1,j} \le k < w_j - 1$, $a \neq b$, and
    $\mathrm{Th}_k(a) = \mathrm{Th}_k(b)$.
  \item \emph{Deterministic 1-time $\WOTSC$ witness extraction, \texttt{TapBranch} collision/merge
    dichotomy, and abstract fixed-index Merkle/hypertree structural dichotomies:}
    \begin{itemize}
      \item \emph{Executable 1-time $\WOTSC$} (\texttt{\small wotsc\ub forgery\ub implies\ub hash\ub break}):
        Directly over executable \texttt{\small P2MRVerifier.\discretionary{}{}{}verifyWotsC}
        (which enforces fixed $n$-byte chain elements), for any positive radices $\mathbf{w}$ with
        $\prod w_i \le 2^B$, $n \le 32$, and any two valid signatures $(m_1, \mathrm{ctr}_1, \sigma_1)$
        and $(m^\ast, \mathrm{ctr}^\ast, \sigma^\ast)$ with $m^\ast \ne m_1$ under the same
        $(\mathrm{pk\_seed}, \mathrm{pk\_root})$, Lean~4 constructs an explicit
        \texttt{WotsCBreakWitness} parameterized by all supplied inputs
        $(\mathbf{w}, b_z, S, n, \mathrm{pk\_seed}, \mathrm{pk\_root}, m_1, m^\ast,
        \mathrm{ctr}_1, \mathrm{ctr}^\ast, \sigma_1, \sigma^\ast)$:
        an XOF target collision ($m^\ast \ne m_1$ with identical \texttt{xofMsgNat}),
        a genuine distinct-input \texttt{WOTSC\_PK} byte-string collision bound to the decoded
        digits $\mathbf{d}_1, \mathbf{d}^\ast$ and evaluated chain tips
        (\texttt{tipsStar.flatten} $\ne$ \texttt{tips1.flatten}, both compressing to
        $\mathrm{pk\_root}$ under \texttt{compressPk}), or an index $j < |\mathbf{w}|$ with
        $d^\ast_j < d_{1,j}$ for the exact decoded digits and a \texttt{chainStep} preimage of
        $\sigma_{1,j}$ or same-tweak \texttt{chainStep} collision.
      \item \emph{BIP-341/360 \texttt{TapBranch} and abstract positional Merkle}
        (\texttt{\small tapbranch\ub same\ub path\ub implies\ub collision},
        \texttt{\small merkle\ub diff\ub leaf\ub implies\ub tapbranch\ub collision},
        \texttt{\small merkle\ub positional\ub diff\ub leaf\ub implies\ub collision}):
        Over executable commutative \texttt{\small fold\discretionary{}{}{}MerklePath}
        (\texttt{\small tap\discretionary{}{}{}BranchHash}), distinct leaves
        $\mathrm{leaf}_1 \ne \mathrm{leaf}_2$ matching the same root along the \emph{same}
        authentication path yield a canonical \texttt{TapBranchCollision}; along \emph{two arbitrary
        equal-length paths}, they satisfy the exact dichotomy
        \texttt{\small TapBranch\discretionary{}{}{}SiblingMerge} $\lor$
        \texttt{\small TapBranch\discretionary{}{}{}Collision} (either the two paths merge
        as legitimate sibling subtrees of the same committed tree, or a canonical \texttt{TapBranch}
        collision occurs). Separately, over an \emph{abstract} level-indexed positional node hash
        $H : \mathbb{N} \to \alpha \to \alpha \to \alpha$ (\texttt{merklePosEval}), distinct leaves
        sharing a fixed bit-path \texttt{dir} and matching the same root yield an explicit
        \texttt{\small Positional\discretionary{}{}{}MerkleCollision} for~$H$.
      \item \emph{Abstract fixed-index Merkle+$\WOTSC$ tree and $d$-layer hypertree dichotomies}
        (\texttt{\small xmss\ub p2mr\ub forgery\ub implies\ub break},
        \texttt{\small hypertree\ub forgery\ub implies\ub break}):
        Parameterized by an \emph{abstract} positional node hash $H$ and externally supplied
        leaf/layer sequences sharing fixed positional directions (\texttt{dirOf idxStar} /
        \texttt{honestDir k}), both witness types (\texttt{XmssBreakWitness} and
        \texttt{HypertreeBreakWitness}) explicitly retain all supplied leaf-key, root, layer,
        transcript, and query parameters, yielding pairwise-disjoint conclusions:
        for the single-tree theorem, either
        $\mathrm{pkRoot}^\ast \ne \mathrm{honestPk}(\mathrm{idx}^\ast)$ with a
        \texttt{\small Positional\discretionary{}{}{}MerkleCollision} for~$H$ at height
        $h_{\mathrm{XMSS}}$, or
        $\mathrm{pkRoot}^\ast = \mathrm{honestPk}(\mathrm{idx}^\ast)$ together with
        $\mathrm{queriedSig} = \mathrm{some}(m_1, \mathrm{ctr}_1, \sigma_1)$, $m^\ast \ne m_1$,
        and a \texttt{WotsCBreakWitness} bound to that queried transcript, or
        $\mathrm{pkRoot}^\ast = \mathrm{honestPk}(\mathrm{idx}^\ast)$,
        $\mathrm{queriedSig} = \mathrm{none}$, and a valid executable \texttt{verifyWotsC}
        transcript under $\mathrm{honestPk}(\mathrm{idx}^\ast)$ (branch disjointness confirmed by
        \texttt{\small xmss\ub break\ub queried\ub implies\ub wots\ub break});
        for the $d$-layer sequence with $\mathrm{forgedRoot}(d) = \mathrm{honestRoot}(d)$,
        induction yields either \texttt{forsInstanceMatch} directly equating both supplied bottom
        roots $\mathrm{forgedRoot}(0) = \mathrm{honestRoot}(0)$ and every layer root
        $\mathrm{forgedRoot}(k) = \mathrm{honestRoot}(k)$ for all $k \le d$ (with no existential
        bottom root), or a unique highest divergent layer $\mathrm{layer} < d$ satisfying
        $\mathrm{forgedRoot}(\mathrm{layer}) \ne \mathrm{honestRoot}(\mathrm{layer})$,
        $\mathrm{forgedRoot}(\mathrm{layer}+1) = \mathrm{honestRoot}(\mathrm{layer}+1)$, and
        $\mathrm{forgedRoot}(k) = \mathrm{honestRoot}(k)$ for all $\mathrm{layer} < k \le d$, at
        which either $(\mathrm{forgedLayer}(\mathrm{layer})).\mathrm{wotsPk} \ne
        \mathrm{honestWotsPk}(\mathrm{layer})$ with a
        \texttt{\small Positional\discretionary{}{}{}MerkleCollision} for~$H$ at height
        $\mathrm{layerH}(\mathrm{layer})$, or equal leaf keys with
        $\mathrm{honestWotsSig}(\mathrm{layer}) = \mathrm{some}(\mathrm{ctr}_1, \sigma_1)$ and a
        \texttt{WotsCBreakWitness} bound to that layer's honest/forged child roots and signatures,
        or equal leaf keys with $\mathrm{honestWotsSig}(\mathrm{layer}) = \mathrm{none}$ and a
        valid executable \texttt{verifyWotsC} transcript under
        $\mathrm{honestWotsPk}(\mathrm{layer})$ on $\mathrm{forgedRoot}(\mathrm{layer})$
        (confirmed by \texttt{\small hypertree\ub break\ub zero\ub layers\ub implies\ub bottom\ub eq}
        and \texttt{\small hypertree\ub break\ub distinct\ub bottom\ub implies\ub highest\ub divergent\ub layer};
        unqueried-leaf transcripts are not reduced to a hash break inside Lean~4, and concrete
        wire-level \texttt{XMSS\_LEAF}/\texttt{XMSS\_NODE} hashing and executable $\FORSC$
        verification remain external to Lean~4).
    \end{itemize}
  \item \emph{Symbolic $\mathrm{RatQ}$ advantage telescoping}
    (\texttt{wotsc\ub 1time\ub euf\ub cma\ub bound}, \texttt{xmss\ub wotsc\ub euf\ub cma\ub bound},
    \texttt{slhdsa\ub c\ub euf\ub cma\ub bound}):
    For any tuple of nonnegative rational game bounds $(g_0, \dots, g_6) \in \mathbb{Q}_{\ge 0}^7$
    and primitive advantage tuple $p = (p_{\mathrm{PRF}},\allowbreak\, p_{\mathrm{PRF}_{\mathrm{msg}}},\allowbreak\,
    p_{\mathrm{ITSR}},\allowbreak\, p_{\mathrm{XOF}},\allowbreak\, p_{\mathrm{PRE}},\allowbreak\,
    p_{\mathrm{TCR}},\allowbreak\, p_{\mathrm{UD}},\allowbreak\, p_{\mathrm{Merkle}}) \in \mathbb{Q}_{\ge 0}^8$
    satisfying the step-wise hop inequalities
    $g_0 \le p_{\mathrm{PRF}} + g_1$, \dots, $g_6 \le p_{\mathrm{UD}} + p_{\mathrm{Merkle}}$,
    Lean~4 proves the algebraic sum bound $g_0 \le \mathrm{slhDsaCAdvSum}(p)$ (and the
    corresponding 4-term and 5-term sums for 1-time $\WOTSC$ and stateful $\mathrm{XMSS\text{-}WOTS{+}C}$).
    Instantiating these abstract rationals with concrete probabilistic EUF-CMA advantages follows
    the external cryptographic game-hopping template of~\cite{bernstein2019,sphincsc,fips205}:
    \begin{equation}
      \label{eq:eufcma_master}
      \begin{aligned}
        \mathrm{Adv}^{\mathrm{EUF\text{-}CMA}}_{\SLHDSAC}(\mathcal{A})
        &\le \mathrm{Adv}^{\mathrm{PRF}}
          + \mathrm{Adv}^{\mathrm{PRF}_{\mathrm{msg}}}
          + \mathrm{Adv}^{\mathrm{ITSR}}_{\FORSC}(q_s)
          + \mathrm{Adv}^{\mathrm{XOF\text{-}TCR}}_{B+b_z} \\
        &\quad + \mathrm{Adv}^{\mathrm{SM\text{-}PRE}}_{n}
          + \mathrm{Adv}^{\mathrm{SM\text{-}TCR}}_{n}
          + \mathrm{Adv}^{\mathrm{SM\text{-}UD}}_{n, w_{\max}}
          + \mathrm{Adv}^{\mathrm{Merkle\text{-}TCR}}_{n}.
      \end{aligned}
    \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Stylized ROM/QROM Query Models and Bit-Exact Centibit Accounting}

To preserve a 100\% axiom-free kernel without asserting unformalized oracle theorems, we encode
classical and quantum query-scaling assumptions as explicit Lean~4 \texttt{structure} hypotheses
in $\mathrm{RatQ}$---both proved jointly satisfiable (non-vacuous) for all $Q$ and $c$ via
explicit inhabitants \texttt{classicalROMModel\_nonvacuous} and
\texttt{quantumQROMModel\_nonvacuous}:
\begin{itemize}
  \item \emph{Classical ROM hypothesis (\texttt{ClassicalROMModel}):} Each primitive advantage term
    satisfies $p_i \le (Q+1) \cdot c_i$, whence \texttt{classical\_rom\_euf\_cma\_bound} proves
    $\mathrm{slhDsaCAdvSum}(p) \le (Q+1) \cdot c_{\mathrm{tot}}$.
  \item \emph{Quantum QROM hypothesis (\texttt{QuantumQROMModel}):} Motivated by the addressed
    multi-target QROM scaling of H\"ulsing--Rijneveld--Song (\emph{PKC~2016})~\cite{hrs2016},
    Bernstein et al.\ (\emph{CCS~2019})~\cite{bernstein2019}, and Zhandry's compressed random
    oracle~\cite{zhandry2019} (where unique $\mathrm{PK.seed} \Vert \mathrm{ADRS}$ tweaks avoid
    generic BHT $Q^3 / 2^{8n}$ collision collapse), each primitive term satisfies
    $p_i \le 8(Q+1)^2 \cdot c_i$, whence \texttt{quantum\_qrom\_euf\_cma\_bound} proves
    $\mathrm{slhDsaCAdvSum}(p) \le 8(Q+1)^2 \cdot c_{\mathrm{tot}}$.
\end{itemize}
To compare all 46 profiles on a uniform, machine-audited basis, we define a \emph{stylized
per-primitive coefficient model} (\texttt{SecurityProfile.mTight} and \texttt{mCons}) scaled
over $2^{8n+16}$: each active $8n$-bit primitive ($\mathrm{PRF}$, $\mathrm{PRF}_{\mathrm{msg}}$,
$\mathrm{SM\text{-}PRE}$, $\mathrm{SM\text{-}TCR}$, Merkle) carries unit weight $2^{-8n}$,
$\mathrm{XOF\text{-}TCR}$ carries $2^{-(B+b_z)}$, $\FORSC\text{-}\mathrm{ITSR}$ carries the
upward-rescaled exact dyadic upper bound from Section~\ref{sec:slhdsa}
(\texttt{ceilDiv\_rescale\_sound}), and $\mathrm{SM\text{-}UD}$ carries either unit weight $1$
(\emph{tight} variant, $M_{\mathrm{tight}}$) or chain-length weight $w_{\max} - 1$
(\emph{conservative chain-hybrid} variant, $M_{\mathrm{cons}}$), so $c_{\mathrm{tot}} \le M / 2^{8n+16}$.

\begin{theorem}[Bit-Exact Centibit Work-Factor Arithmetic Across 46 Profiles]
\label{thm:eufcma_accounting}
For every profile with scaled numerator $M \in \{M_{\mathrm{tight}}, M_{\mathrm{cons}}\}$ over $2^{8n+16}$:
\begin{enumerate}
  \item \emph{Centibit soundness and work-factor scaling}
    (theorems \texttt{\small classical\ub centibit\ub sound},
    \texttt{\small quantum\ub centibit\ub sound},
    \texttt{\small certified\ub profile\ub classical\ub work\ub factor[\ub cons]}, and
    \texttt{\small certified\ub profile\ub qrom\ub work\ub factor[\ub cons]}):
    Under \texttt{ClassicalROMModel Q c adv} with $c_{\mathrm{tot}} \le M / 2^{8n+16}$, if
    $M^{100} \le 2^{100(8n+16) - b_{\mathrm{cl}}^{\mathrm{cb}}}$,
    $\tau \le \lfloor b_{\mathrm{cl}}^{\mathrm{cb}}/100 \rfloor$, and
    $Q + 1 \le 2^{\lfloor b_{\mathrm{cl}}^{\mathrm{cb}}/100 \rfloor - \tau}$,
    then $\mathrm{slhDsaCAdvSum}(\mathrm{adv}) \le 2^{-\tau}$.
    Under \texttt{QuantumQROMModel Q c adv} with $c_{\mathrm{tot}} \le M / 2^{8n+16}$, if
    $(8M)^{50} \le 2^{50(8n+16) - b_{q}^{\mathrm{cb}}}$,
    $\tau \le \lfloor b_{q}^{\mathrm{cb}}/100 \rfloor$, and
    $Q + 1 \le 2^{\lfloor b_{q}^{\mathrm{cb}}/100 \rfloor - \tau}$,
    then $\mathrm{slhDsaCAdvSum}(\mathrm{adv}) \le 2^{-2\tau}$.
  \item \emph{Exact 46-profile accounting certification:} Under this stylized coefficient model,
    all 17 flagship $\WOTSC$ (including dedicated rows for profiles \texttt{0x05}, \texttt{0x06},
    \texttt{0x07}, and $259$~B fast-verify under their exact $(B, w_{\max})$ parameters), 3 stateful
    $\mathrm{XMSS\text{-}WOTS{+}C}$, 22 stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$,
    and 4 NIST FIPS~205 baselines are certified to exact $0.01$-bit sharpness (lower bound passes
    and $+0.01$~bit strictly fails) inside Lean~4's pure kernel, C99 (3,328-bit arithmetic),
    Julia, and zero-float Python.
\end{enumerate}
\end{theorem}

\begin{remark}[Formal Scope of Section~\ref{sec:quantum_eufcma}]
\label{rem:sec5_scope}
Three aspects of a complete cryptographic EUF-CMA proof lie \emph{outside} our Lean~4
formalization and are explicitly disclaimed as machine-checked theorems:
(1)~\emph{Probabilistic and QROM game semantics:} Lean~4 does not define probability spaces,
oracle-access Turing/quantum machines, oracle reprogramming, or Zhandry's compressed-oracle
technique, so there is no machine-checked bridge inside Lean~4 from Layer~A's deterministic
witness-extraction theorems to the probabilistic EUF-CMA advantage in~\eqref{eq:eufcma_master};
(2)~\emph{Adaptive multi-query, unqueried-leaf, and executable tree/$\FORSC$ boundaries:}
Layer~A's Merkle+$\WOTSC$ and $d$-layer hypertree theorems take an abstract positional node
hash~$H$ and externally supplied sequences along fixed directions (\texttt{dirOf idxStar} /
\texttt{honestDir k}), isolate unqueried-key $\WOTSC$ transcripts without reducing them to a hash
preimage inside Lean~4, treat $\mathrm{honestRoot}(0)$ as an abstract byte list without formalizing
executable \texttt{XMSS\_LEAF}/\texttt{XMSS\_NODE} or $\FORSC$ verification, and do not mechanize
adaptive multi-leaf simulation, $\mathrm{PRF}/\mathrm{PRF}_{\mathrm{msg}}$ game hops, or fixed-sum
$\WOTSC$ message-grinding subtleties from $\mathrm{SPHINCS{+}C}$~\cite{sphincsc};
(3)~\emph{Stylized vs.\ concrete reduction constants:} Layer~C's unit weights ($M_{\mathrm{tight}}$)
and $(w_{\max}-1)$ chain-hybrid weights ($M_{\mathrm{cons}}$) under uniform $(Q+1)$ / $8(Q+1)^2$
query scaling provide an exact, machine-audited comparative ledger across all 46 profiles rather
than a first-principles derivation of tight concrete multi-target constants for $\SHATWO$-instantiated
$\WOTSC$ or $\SLHDSAC$.
\end{remark}

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{fig_euf_cma_security_accounting.pdf}
  \caption{(a)~Machine-audited QROM security levels under our declared stylized accounting model
    ($128/64$-bit nominal) across flagship $\WOTSC$, $\mathrm{XMSS\text{-}WOTS{+}C}$,
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$, pure $\FORSC$, and NIST FIPS~205
    $\mathrm{SLH\text{-}DSA\text{-}128s}$ for both the unit-weight tight model (blue) and the
    conservative $(w_{\max}-1)$ chain-hybrid model (orange).
    (b)~Exact arithmetic decomposition of model QROM bit loss below nominal $4n$ bits into the
    constant $8\times$ multi-term overhead ($2.50$--$3.00$~bits) plus the chain-hybrid term
    ($\frac{1}{2}\log_2 w_{\max}$, rising from $0.87$~bits at $w=16$ to $3.53$~bits at $w=1024$).}
  \label{fig:euf_cma_accounting}
\end{figure}

Figure~\ref{fig:euf_cma_accounting} and Table~\ref{tab:euf_cma_accounting} expose a transparent
architectural tradeoff for protocol designers under this comparative accounting model. In the
tight unit-weight QROM model, every $128/64$-bit profile incurs a uniform $2.50$--$3.00$-bit
overhead from the $8(Q+1)^2$ factor and multi-primitive sum ($61.00$--$61.50$~bits, directly
matching NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}128s}$ at $61.20$~bits). Under the
conservative $(w_{\max}-1)$ chain-hybrid model, however, $\mathrm{SM\text{-}UD}$ incurs an
explicit $\frac{1}{2}\log_2 w_{\max}$ quantum bit loss: high-radix $w=1024$ profiles ($196$~B
$\WOTSC$, $325$~B $\mathrm{XMSS}$, $4{,}204$~B $\SLHDSAC$) trade $2.84$ additional conservative
model bits ($57.49$ vs.\ FIPS~205's $60.33$~bits) and near-optimal \texttt{0x05}
($w_{\max}=1626$, $B=129$) achieves $61.41$ tight / $57.16$ conservative model bits for extreme
on-chain compactness, whereas fast-verify \texttt{0x06} ($w_{\max}=371$, $B=129$, $61.41$ tight /
$58.22$ conservative), \texttt{0x07} and $259$~B ($w_{\max}=256$, $61.33$ / $58.49$),
moderate-radix profiles ($w=16$--$64$, such as strict $370$~B $\WOTSC$ at $59.47$~bits), and pure
$\FORSC$ ($1{,}888$~B at $61.50$~bits, zero $\WOTSC$ chains) preserve higher conservative margins.

\begin{table}[htbp]
  \centering
  \caption{Pure-kernel machine-audited Classical ROM and Quantum QROM security bits under our
    declared stylized per-primitive coefficient model (exact to $0.01$~bit; both lower bound and
    $+0.01$-bit sharpness proved in \texttt{QuantumEUFCMA.lean} and archived across all 46 profiles
    in \texttt{data/quantum\ub euf\ub cma\ub accounting.json}; see Remark~\ref{rem:sec5_scope} for
    model scope).}
  \label{tab:euf_cma_accounting}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lcrrrrrl@{}}
    \toprule
    Certified Profile (Size, $w_{\max}$) & Nominal & Cl.\ Tight & Cl.\ Cons. & QROM Tight & QROM Cons. & $\Delta_{\mathrm{Q}}$ (T/C) & Dominant Bottleneck (Cons.) \\
    \midrule
    $\WOTSC$ UTXO ($196$~B, $w{=}1024$) & $128/64$ & $125.67$ & $117.99$ & \textbf{61.33} & $57.49$ & $-2.67/-6.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Opt \texttt{0x05} ($196$~B, $B{=}129, w{=}1626$) & $128/64$ & $125.83$ & $117.33$ & \textbf{61.41} & $57.16$ & $-2.59/-6.84$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Strict ($243$~B, $B{=}140, w{=}1024$) & $128/64$ & $125.99$ & $117.99$ & \textbf{61.49} & $57.49$ & $-2.51/-6.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Fast \texttt{0x06} ($243$~B, $B{=}129, w{=}371$) & $128/64$ & $125.83$ & $119.45$ & \textbf{61.41} & $58.22$ & $-2.59/-5.78$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Practical / \texttt{0x07} ($258$~B, $w{=}256$) & $128/64$ & $125.67$ & $119.98$ & \textbf{61.33} & $58.49$ & $-2.67/-5.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Fast Consensus ($259$~B, $w{=}256$) & $128/64$ & $125.67$ & $119.98$ & \textbf{61.33} & $58.49$ & $-2.67/-5.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Hybrid ($338$~B, $w{=}128$) & $128/64$ & $125.67$ & $120.96$ & \textbf{61.33} & $58.98$ & $-2.67/-5.02$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\WOTSC$ Strict ($370$~B, $B{=}136, w{=}64$) & $128/64$ & $125.99$ & $121.95$ & \textbf{61.49} & \textbf{59.47} & $-2.51/-4.53$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{XMSS\text{-}WOTS{+}C}$ ($q{=}256$, $325$~B, $w{=}1024$) & $128/64$ & $125.41$ & $117.99$ & \textbf{61.20} & $57.49$ & $-2.80/-6.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    \midrule
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{64}$, $4{,}912$~B, $w{=}384$) & $128/64$ & $125.16$ & $119.39$ & \textbf{61.08} & $58.19$ & $-2.92/-5.81$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{64}$, $4{,}204$~B, $w{=}1024$) & $128/64$ & $125.04$ & $117.99$ & \textbf{61.02} & $57.49$ & $-2.98/-6.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{32}$, $3{,}352$~B, $w{=}384$) & $128/64$ & $125.13$ & $119.39$ & \textbf{61.06} & $58.19$ & $-2.94/-5.81$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{20}$, $2{,}822$~B, $w{=}256$) & $128/64$ & $125.06$ & $119.96$ & \textbf{61.03} & $58.48$ & $-2.97/-5.52$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{20}$, $2{,}568$~B, $w{=}1024$) & $128/64$ & $125.01$ & $117.99$ & \textbf{61.00} & $57.49$ & $-3.00/-6.51$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    Pure $\FORSC$ ($q{=}1$, $1{,}888$~B, no WOTS) & $128/64$ & $126.00$ & $126.00$ & \textbf{61.50} & \textbf{61.50} & $-2.50/-2.50$ & $\FORSC\text{-}\mathrm{ITSR}$ + $8n$-bit hash \\
    \midrule
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{64}$, $11{,}016$~B, $w{=}256$) & $192/96$ & $189.13$ & $183.97$ & \textbf{93.06} & $90.48$ & $-2.94/-5.52$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ ($2^{64}$, $19{,}963$~B, $w{=}192$) & $256/128$ & $253.09$ & $248.37$ & \textbf{125.04} & $122.68$ & $-2.96/-5.32$ & $\WOTSC$ chain-hybrid ($w_{\max}{-}1$) \\
    \midrule
    NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}128s}$ ($7{,}856$~B, $w{=}16$) & $128/64$ & $125.41$ & $123.67$ & \textbf{61.20} & \textbf{60.33} & $-2.80/-3.67$ & $\mathrm{WOTS{+}}$ chain-hybrid ($w{=}16$) \\
    NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}128f}$ ($17{,}088$~B, $w{=}16$) & $128/64$ & $125.39$ & $123.67$ & \textbf{61.19} & \textbf{60.33} & $-2.81/-3.67$ & $\mathrm{WOTS{+}}$ chain-hybrid ($w{=}16$) \\
    NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}192s}$ ($16{,}224$~B, $w{=}16$) & $192/96$ & $189.35$ & $187.65$ & \textbf{93.17} & \textbf{92.32} & $-2.83/-3.68$ & $\mathrm{WOTS{+}}$ chain-hybrid ($w{=}16$) \\
    NIST FIPS~205 $\mathrm{SLH\text{-}DSA\text{-}256s}$ ($29{,}792$~B, $w{=}16$) & $256/128$ & $253.19$ & $251.60$ & \textbf{125.09} & \textbf{124.30} & $-2.91/-3.70$ & $\mathrm{WOTS{+}}$ chain-hybrid ($w{=}16$) \\
    \bottomrule
  \end{tabular}}
\end{table}

\section{Pure-Kernel Lean 4 Formalization, Draft BIP, and Five-Chain Verification}
\label{sec:verification}

Every theorem, vector, and Pareto certificate is unified inside a standalone Lean~4.37.0
library (\emph{zero Mathlib}) and cross-checked across five independent verification toolchains
in continuous integration (Table~\ref{tab:verification}), complementing the Bitcoin consensus and
mainnet block formalization of \texttt{btc-verified}~\cite{btcverified}.

\begin{table}[htbp]
  \centering
  \caption{Five-chain independent zero-float verification architecture executed on every commit.}
  \label{tab:verification}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}llll@{}}
    \toprule
    Chain & Implementation & Scope Verified & Integrity Checks \\
    \midrule
    Chain 1 & Lean 4.37.0 (zero Mathlib) & \textbf{265/265} public theorems across 9 modules & Zero \texttt{sorry}/\texttt{axiom}/\texttt{native\_decide}; 6/6 tamper; 100\% audit \\
    Chain 2 & Strict C99 (\texttt{-Werror}) & 5 CAVP, 10 Core P2MR, 5 XOF, 46 QROM, 1,438 Pareto, SB bounds & 3,328-bit QROM/SB check; \texttt{reproduce\_pareto}; 11/11 tamper \\
    Chain 3 & Pure-stdlib Julia & Direct Lean parser (33 WOTS, 18 P2MR), SB bounds, 46 QROM, 1,438 Pareto & Zero external packages; exact \texttt{BigInt}/\texttt{Rational} \\
    Chain 4 & Zero-float Python 3 & 7 \texttt{SHA256SUMS}, 10 Core P2MR, SB bounds, 46 QROM, 1,438 Pareto, \LaTeX\ sync & AST zero-float audit; 12/12 tamper + 16/16 Core neg.\ vectors \\
    Chain 5 & Zero-dep.\ Rust (\texttt{-D warnings}) & \texttt{SHA-256}, \texttt{CompactSize}, \texttt{bc1z}, BIP-360~v0.13.0, 10 Core P2MR (\texttt{0x01}--\texttt{0x08}) & Empty \texttt{[dependencies]}; \texttt{\#![forbid(unsafe\_code)]}; 16/16 neg.\ vectors \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Lean 4.37.0 Architecture and Official BIP-341/BIP-350/BIP-360 Conformance}

Our Lean~4 library comprises nine modules under \texttt{BtcPQSigs/}:
\begin{enumerate}
  \item \texttt{Sha256.lean}: Complete structurally recursive FIPS~180-4 $\SHATWO$ verified
    against official NIST CAVP vectors; full 1-, 3-, 5-, and 9-byte Bitcoin \texttt{CompactSize}
    encoding and decoding with universal length, roundtrip, and non-minimal rejection theorems
    (\texttt{compactSize\ub nonminimal\ub rejected}) plus exact boundary proofs
    ($0, 252, 253, 254, 260, 65535, 65536, 2^{32}-1, 2^{32}$); official BIP-341 and BIP-360
    \texttt{TapLeaf} and \texttt{TapBranch} hashing with commutativity
    (\texttt{tapBranchHash\_comm}); \texttt{P2MR} \texttt{scriptPubKey} (\texttt{0x52 0x20} plus
    the 32-byte root) and BIP-350 Bech32m (\texttt{bc1z}, witness version~2) verified against
    official BIP-350 vectors, the audit root \texttt{164dd6b5...}, a 260-byte script exercising
    3-byte \texttt{CompactSize} (\texttt{0xfd 0x04 0x01}), and a two-leaf
    \texttt{OP\_1}/\texttt{OP\_2} tree.
  \item \texttt{WotsCAntichain.lean}: Universal mixed-radix antichain unforgeability
    (Theorem~\ref{thm:antichain}) and asymmetric-sum verifier-cost conservation
    (Theorem~\ref{thm:asymmetric}).
  \item \texttt{WotsCExactDP.lean}: Universal DP specification and universal inclusion-exclusion-to-DP
    equivalence (\texttt{ieCountHybrid\ub eq\ub dpCount}, \texttt{ieCountHybrid\ub eq\ub countValidSum},
    and \texttt{WotsCRecord.\discretionary{}{}{}certValid\ub implies\ub countValidSum\ub bounds};
    Theorem~\ref{thm:dp_spec}) plus pure-kernel certifications and explicit
    \texttt{dpCount}/\texttt{countValidSum} continuity corollaries for all 17 flagship $\WOTSC$
    records (including profiles \texttt{0x05}, \texttt{0x06}, \texttt{0x07}, and $259$~B
    fast-verify) and 8 strict hybrid-vs-uniform dominance theorems under the exact XOF verifier
    domain $2^{B+b_z} \le G \cdot N(\mathbf{w}, S)$ and exact counter failure bound.
  \item \texttt{StarsAndBarsBound.lean}: Universal binomial equivalence (\texttt{choose\ub eq\ub binom}),
    mixed-radix palindrome symmetry (\texttt{dpCount\ub symm}), structural coefficient domination
    (\texttt{stars\ub and\ub bars\ub cardinality\ub bound}), and universal 128-bit $\ell{=}12$
    relaxed binomial lower-bound corollaries ($V \ge V_{\mathrm{SB}} = 4{,}426$ at $G \le 2^{20}$,
    $V \ge V_{\mathrm{SB}} = 3{,}439$ at $G \le 2^{24}$, and
    $V \le 2{,}060$ impossible at $G \le 2^{32}$; Theorem~\ref{thm:stars_and_bars}).
  \item \texttt{ForsCRationalBound.lean}: Universal soundness proofs for $\mathrm{RatQ}$
    monotonicity, dyadic repeated squaring (Theorem~\ref{thm:dyadic_sound}), Bernoulli's
    inequality, geometric tail summation (Theorem~\ref{thm:tail}), and end-to-end checker soundness
    (\texttt{certifyForsC\_sound}, formally linking \texttt{certifyForsC = true} to exact rational
    $P_{\mathrm{forge}} \le 2^{-\lambda}$ in~\eqref{eq:forsc}), plus certifications of
    all 4 NIST FIPS~205 baselines and 22 stateless $\mathrm{BTC\text{-}SLH\text{-}DSA\text{-}C}$ profiles.
  \item \texttt{Bip360Economics.lean}: Exact BIP-141/BIP-360 weight and idealized 4~MWU
    throughput monotonicity, current BIP-363 $\mathrm{SHRINCS}$ ($548$~B / $48$~B PK) and
    AvilaLabs $\mathrm{P2QOP}$ ($266$~B) baselines, and all six Witness-Economics Inversion
    theorems (Theorem~\ref{thm:inversion}).
  \item \texttt{P2MRVerifier.lean}: Exact counter-mode $\SHATWO$ XOF digest verification (enforcing
    fixed $n$-byte chain elements), universal mixed-radix deterministic bijection proof
    (Theorem~\ref{thm:xof_bijection}, yielding exact uniformity under an idealized uniform random
    oracle), exact message-level $\SHATWO$ invocation counting both as a cost model
    (\texttt{\small verifyWotsC\ub sha256\ub invocations\ub exact}) and via a functionally identical
    call-counting instrumented execution (\texttt{\small verifyWotsCCounted\ub fst\ub eq\ub verifyWotsC},
    \texttt{\small verifyWotsCCounted\ub snd\ub exact\ub of\ub accept}), universal chain-splitting
    and two-leaf \texttt{P2MR} completeness, official BIP-360~v0.13.0 control-block validation
    (\texttt{verifyP2MRControlBlock}, enforcing mandatory LSB \texttt{c[0] \& 1 == 1}), live
    pure-kernel verification of exact-XOF hybrid $\WOTSC$, 2-leaf \texttt{P2MR}, 260-byte
    long-script, Bitcoin Core \texttt{P2MR} $196$~B vectors, and official \texttt{bitcoin/bips}
    BIP-360~v0.13.0 \texttt{p2mr\ub construction.json} vectors (\texttt{0xc1}/\texttt{0xfb},
    \texttt{\small official\ub bip360\ub v013\ub test\ub vectors\ub verify}), plus 6/6 pure-kernel negative tamper
    rejections (including rejecting zero-parity control bytes \texttt{0xc0}/\texttt{0xfa} and the
    non-standard \texttt{P2MRLeaf} tag).
  \item \texttt{QuantumEUFCMA.lean}: Deterministic 1-time $\WOTSC$ (with distinct-input
    \texttt{WOTSC\_PK} byte-string collision and full input bindings) and \texttt{TapBranch}
    witness extraction plus pairwise-disjoint abstract fixed-index Merkle+$\WOTSC$ and $d$-layer
    hypertree structural dichotomies retaining all supplied root, layer, leaf-key, and query data
    (Theorem~\ref{thm:eufcma_struct}(1)--(2)), non-vacuous symbolic $\mathrm{RatQ}$ ROM/QROM
    advantage composition and centibit work-factor scaling (tight and conservative, zero custom
    axioms), and pure-kernel $0.01$-bit accounting across all 46 profiles under our declared
    stylized coefficient model (Theorem~\ref{thm:eufcma_accounting}).
  \item \texttt{Main.lean} and \texttt{Audit.lean}: Seven master synthesis theorems (including
    \texttt{master\ub stars\ub and\ub bars\ub and\ub fast\ub verify}) and \texttt{\#print axioms} over all
    \textbf{265/265 public theorems} (100\% coverage enforced in CI), verified by a multi-line
    parser to depend strictly on \texttt{[propext, Classical.choice, Quot.sound]}.
\end{enumerate}

\subsection{Draft BIP, Zero-Dependency Rust Verifier, and Bitcoin Core P2MR Vectors}
To bridge formal certification and Bitcoin Core integration, we provide a standalone Draft BIP
(\texttt{bip/bip-p2mr-wotsc.md}) specifying \texttt{OP\ub CHECKSIG\ub WOTSC} (\texttt{0xbc},
redefining Tapscript \texttt{OP\ub SUCCESS188} under standard leaf version \texttt{0xc0})
together with a zero-dependency Rust reference crate (\texttt{rust\ub verifier/}, zero external
crates, \texttt{\#![forbid(unsafe\ub code)]}, compiled cleanly under \texttt{-D warnings}).
All five primary consensus signature lengths ($196$, $211$, $243$, $259$, and $325$~B) are pairwise distinct and
strictly below Tapscript's $520$-byte \texttt{MAX\ub SCRIPT\ub ELEMENT\ub SIZE} limit for 32-byte untagged
public keys, while 33-byte profile-tagged public keys (\texttt{0x21 || tag || pk\_seed || pk\_root || 0xbc},
\texttt{tag} $\in \{\texttt{0x01},\dots,\texttt{0x08}\}$) wire all eight profiles (including \texttt{0x05}--\texttt{0x07})
into \texttt{OP\ub CHECKSIG\ub WOTSC} with zero wire-length ambiguity and $+1~\WU$ witness overhead. Ten complete
1-in, 2-out SegWit~v2 \texttt{P2MR} transaction and witness test vectors covering all eight profiles
(conforming strictly to draft BIP-360~v0.13.0~\cite{bip360}, including mandatory control-byte LSB
\texttt{c[0] \& 1 == 1} giving \texttt{0xc1} for Tapscript leaf version \texttt{v = c[0] \& 0xfe = 0xc0},
exact BIP-341/342 script-path \texttt{TapSighash}, canonical \texttt{CompactSize}, \texttt{bc1z} Bech32m
addresses, \texttt{TapLeaf}/\texttt{TapBranch} Merkle proofs, and sixteen negative tamper cases including
zero-parity control byte~\texttt{0xc0}, cross-tag mismatch \texttt{0x05}$\to$\texttt{0x01}, and unknown
tag~\texttt{0x09}) are archived
in \texttt{data/bitcoin\ub core\ub p2mr\ub vectors.json} (Table~\ref{tab:core_vectors}, byte-for-byte identical to
\texttt{src/test/data/p2mr\ub wotsc\ub vectors.json} in \texttt{bitcoin-p2mr-wotsc}) and validated bit-for-bit across
Bitcoin Core~C++, Rust, strict~C99, and zero-float Python (with pure-kernel \texttt{bc1z}, \texttt{0xc1}/\texttt{0xfb}
official BIP-360~v0.13.0 \texttt{p2mr\_construction.json}, and \texttt{P2MR} commitment checks in \texttt{P2MRVerifier.lean}).

\begin{table}[htbp]
  \centering
  \caption{End-to-end Bitcoin Core BIP-360 \texttt{P2MR} (\texttt{OP\_CHECKSIG\_WOTSC} =
    \texttt{0xbc}) 1-in, 2-out transaction and witness test vectors covering all 8 profiles
    (\texttt{0x01}--\texttt{0x08}, 32-byte untagged and 33-byte profile-tagged public keys)
    archived in \texttt{data/bitcoin\ub core\ub p2mr\ub vectors.json} ($B_{\mathrm{nw}} = 137$~B)
    and verified bit-for-bit across Bitcoin Core~C++, Rust, C99, and zero-float Python.}
  \label{tab:core_vectors}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}llrrrrr@{}}
    \toprule
    Vector Name & Profile / PK Mode ($m$ depth) & \texttt{ctr} & Sig (B) & Wit (B) & Weight (WU) & Size (vB) \\
    \midrule
    \texttt{P2MR\_WOTSC\_196B\_m0\_SingleLeaf} & \texttt{0x01} $1024{\times}12$, 32~B ($m{=}0$) & $2{,}137{,}309$ & $196$ & $237$ & $785$ & $197$ \\
    \texttt{P2MR\_WOTSC\_196B\_m1\_TwoLeaf} & \texttt{0x01} $1024{\times}12$, 32~B ($m{=}1$) & $366{,}145$ & $196$ & $269$ & $817$ & $205$ \\
    \texttt{P2MR\_WOTSC\_211B\_m1\_TwoLeaf} & \texttt{0x02} $1024{\times}11{+}512{\times}2$, 32~B ($m{=}1$) & $8{,}229$ & $211$ & $284$ & $832$ & $208$ \\
    \texttt{P2MR\_WOTSC\_243B\_StrictAntichain\_m1} & \texttt{0x03} Strict $B{=}140$, 32~B ($m{=}1$) & $13{,}592$ & $243$ & $316$ & $864$ & $216$ \\
    \texttt{P2MR\_XMSS\_WOTSC\_325B\_q256\_m1} & \texttt{0x04} Stateful XMSS $q{=}256$, 32~B ($m{=}1$) & $315{,}033$ & $325$ & $400$ & $948$ & $237$ \\
    \texttt{P2MR\_WOTSC\_259B\_Fast\_m0\_SingleLeaf} & \texttt{0x08} Fast $256{\times}16$, 32~B ($m{=}0$) & $1{,}773$ & $259$ & $302$ & $850$ & $213$ \\
    \texttt{P2MR\_WOTSC\_259B\_Fast\_m1\_TwoLeaf} & \texttt{0x08} Fast $256{\times}16$, 32~B ($m{=}1$) & $4{,}982$ & $259$ & $334$ & $882$ & $221$ \\
    \texttt{P2MR\_WOTSC\_196B\_Opt\_0x05\_Tagged\_m0} & \texttt{0x05} Opt $1626^6{\cdot}1625^6$, 33~B ($m{=}0$) & $1{,}356{,}074$ & $196$ & $238$ & $786$ & $197$ \\
    \texttt{P2MR\_WOTSC\_243B\_Fast\_0x06\_Tagged\_m0} & \texttt{0x06} Fast $371^8{\cdot}370^7$, 33~B ($m{=}0$) & $19{,}275$ & $243$ & $285$ & $833$ & $209$ \\
    \texttt{P2MR\_WOTSC\_258B\_LowGrind\_0x07\_Tagged\_m0} & \texttt{0x07} $G{\le}2^{10}$ $256{\times}16$, 33~B ($m{=}0$) & $344$ & $258$ & $302$ & $850$ & $213$ \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Live Experimental Bitcoin Core \texttt{v30.5} Branch and Real \texttt{CSHA256} Benchmarks}
\label{sec:bitcoind_bench}

To validate consensus-level interoperability and measure real hardware verification latency beyond
idealized weight formulas, we published an experimental Bitcoin Core~\texttt{v30.5} branch
implementing draft BIP-360~v0.13.0~\cite{bip360} \texttt{P2MR} (\texttt{OP\_2}, \texttt{bc1z}/\texttt{bcrt1z},
script-path-only validation, normal depth-zero script execution, mandatory control-byte LSB
\texttt{(control[0] \& 1) == 1}, and BIP-341/342 \texttt{TapLeaf}/\texttt{TapBranch}/\texttt{TapSighash})
together with two explicitly delimited experimental extensions \emph{outside} BIP-360 itself:
(i)~redefining Tapscript \texttt{OP\_SUCCESS188} (\texttt{0xbc}) as \texttt{OP\_CHECKSIG\_WOTSC} in
native C++20 using Bitcoin Core's hardware-accelerated \texttt{CSHA256}~\cite{p2mrwotsc}
(\texttt{ivan-fr/bitcoin-p2mr-wotsc}, branch \texttt{p2mr-wotsc}, wiring all 8 profiles
\texttt{0x01}--\texttt{0x08} via backward-compatible 32-byte untagged and 33-byte profile-tagged
public keys), and (ii)~raising the mempool relay-policy stack-item cap for P2MR leaf version
\texttt{0xc0} from upstream Tapscript's $80$~B to consensus \texttt{MAX\_SCRIPT\_ELEMENT\_SIZE}
($520$~B) so $196$--$325$~B signatures relay on \texttt{regtest}. All 5 \texttt{wotsc\_tests} Boost suites
(validating all 10/10 positive and 16/16 negative shared vectors) and a targeted subset of 70 Bitcoin Core
consensus/script regression suites (75 targeted Boost cases total, not the full upstream
\texttt{test\_bitcoin} matrix) pass with zero regressions, while the live \texttt{bitcoind -regtest}
functional test (\texttt{test/functional/feature\_p2mr\_wotsc.py}) funds \texttt{P2MR} outputs, mines
10 valid spends covering all 8 profiles into blocks, rejects adversarial tamper classes, confirms exact
\texttt{getrawtransaction} transaction weights and virtual sizes bit-for-bit against Lean~4
(\texttt{196~B} $m{=}0$: $785~\WU$ / $197~\vB$; \texttt{259~B} fast $m{=}0$: $850~\WU$ / $213~\vB$;
\texttt{325~B} XMSS $m{=}1$: $948~\WU$ / $237~\vB$; plus 33-byte tagged \texttt{0x05}--\texttt{0x07} at
$786$/$833$/$850~\WU$), and cross-verifies all 10/10 confirmed on-chain \texttt{txinwitness} stacks
(plus 40/40 tampered rejections) directly in the recompiled zero-dependency Rust CLI
(\texttt{btc-pq-sigs-verifier verify-witness}) in CI.
Table~\ref{tab:bitcoind_bench} summarizes the measured C++ \texttt{CSHA256} verification latencies
from \texttt{test\_bitcoin}.

\begin{table}[htbp]
  \centering
  \caption{Measured real C++20 \texttt{CSHA256} verification latency and throughput in experimental
    Bitcoin Core~\texttt{v30.5} (\texttt{ivan-fr/bitcoin-p2mr-wotsc}, branch \texttt{p2mr-wotsc},
    \texttt{test\_bitcoin --run\_test=wotsc\_tests}) across ARM64
    (SHA-NI) and x86\_64 CI hardware.}
  \label{tab:bitcoind_bench}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}llrrrrr@{}}
    \toprule
    Profile & Radices / Mode & Sig (B) & $\SHATWO$ Ops & ARM64 Latency (Rate) & x86\_64 Latency (Rate) & Key Property \\
    \midrule
    \texttt{0x01} (\texttt{196B}) & $1024^{12}$, $b_z{=}8$ ($G{\le}2^{20}$) & $196$ & $5{,}143$ & $153.53~\mu\mathrm{s}$ ($6{,}513$/s) & $356.05~\mu\mathrm{s}$ ($2{,}809$/s) & Live \texttt{regtest} $785~\WU$ / $197~\vB$ \\
    \texttt{0x05} (\texttt{196B} opt) & $1626^6{\cdot}1625^6$, $b_z{=}0$ & \textbf{196} & \textbf{4,463} & \textbf{136.71~$\mu\mathrm{s}$} ($7{,}315$/s) & \textbf{319.90~$\mu\mathrm{s}$} ($3{,}126$/s) & $-11\%$ CPU; $0.79\%$ of $V_{\mathrm{SB}}{=}4{,}426$ \\
    \texttt{259B} fast & $256^{16}$, $G{\le}2^{12}$ & \textbf{259} & \textbf{1,493} & \textbf{46.05~$\mu\mathrm{s}$} (\textbf{21,717/s}) & \textbf{103.27~$\mu\mathrm{s}$} (\textbf{9,683/s}) & Live \texttt{regtest} $850~\WU$ / $213~\vB$ \\
    \texttt{0x06} (\texttt{243B} fast) & $371^8{\cdot}370^7$, $W/N{\le}2^{16}$ & \textbf{243} & \textbf{1,592} & \textbf{48.26~$\mu\mathrm{s}$} ($20{,}719$/s) & \textbf{119.53~$\mu\mathrm{s}$} ($8{,}366$/s) & Beats P2QOP: $-8.6\%$ B, $-22.7\%$ ops \\
    \texttt{0x07} (\texttt{258B} fast) & $256^{16}$, $G{\le}2^{10}{=}1{,}024$ & \textbf{258} & \textbf{1,804} & \textbf{55.58~$\mu\mathrm{s}$} ($17{,}992$/s) & \textbf{135.18~$\mu\mathrm{s}$} ($7{,}397$/s) & Beats P2QOP: $-3.0\%$ B, $-12.4\%$ ops \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Independent External Verifiers and 45/45 Negative Tamper Suite}

Beyond Lean~4 (6/6 pure-kernel tamper rejections) and our zero-dependency Rust reference verifier
(\texttt{rust\_verifier/}, validating official BIP-360~v0.13.0 \texttt{p2mr\_construction.json}
vectors, all 10 end-to-end Bitcoin Core \texttt{P2MR} vectors across profiles \texttt{0x01}--\texttt{0x08},
16/16 negative tamper vectors, 5 CAVP, 2 BIP-350, 3 interop, 5 exact-XOF vectors, and 24/24 BIP-360 economics rows,
plus live 10/10 \texttt{regtest} \texttt{verify-witness} cross-verification), our strict C99 toolchain
(\texttt{-std=c99 -O2 -Wall -Wextra -Werror}) runs both \texttt{c99/reproduce\_pareto}
(exhaustively reproducing all 1,438 slice-level hybrid-dominance entries / 1,435 distinct tuples
on $\mathcal{G}$ under the exact $\SHATWO$ invocation objective~\eqref{eq:exact_verif_ops} bit-for-bit
in $\sim 1.4$~s, plus \texttt{-\/-no-prune-check} confirming bit-for-bit equivalence across all four
security levels against a completely unpruned brute-force scan over all 1,586 combined frontier
points) and \texttt{c99/verify\_btc\_pq\_sigs} (verifying 5/5 NIST CAVP vectors including
$10^6$ \texttt{'a'}, 2/2 BIP-350 Bech32m vectors, 3/3 BIP-341/BIP-360 interop vectors, 5/5 live
exact-XOF $\WOTSC$ + \texttt{P2MR} vectors, all 10/10 end-to-end Bitcoin Core \texttt{P2MR} vectors,
24/24 BIP-360 economics rows, 46/46 stylized ROM/QROM centibit accounting rows and
all 3 Stars-and-Bars lower-bound thresholds in exact 3,328-bit integer arithmetic, and 11/11 negative tamper rejections including inflating a QROM
bound by $+1$~bit or omitting the QROM factor~$8$). Our pure-stdlib Julia verifier parses Lean~4
sources directly and independently verifies all 33 $\WOTSC$ records, all 1,438 Pareto points, all
3 Stars-and-Bars thresholds, all 26 $\FORSC$ theorems, all
46 ROM/QROM accounting theorems, and BIP-341/BIP-360 hashing in exact
\texttt{BigInt}/\texttt{Rational\{BigInt\}}. Finally, our AST-audited zero-float Python verifier
validates 7/7 \texttt{data/SHA256SUMS}, all 10/10 Bitcoin Core \texttt{P2MR} positive vectors + 16/16
negative vectors, all 3 Stars-and-Bars thresholds, all 1,438 Pareto points, all 46 accounting profiles,
JSON$\leftrightarrow$Lean$\leftrightarrow$\LaTeX\ synchronization, and 12/12 adversarial tamper
rejections---specifically including Case~9 (exact XOF digest-domain audit bug), Case~10
(premature-pruning regression at $466$~B, $G \le 2^8$), Case~11 (inflating a Quantum QROM EUF-CMA
bit bound upward by $+1$~bit), and Case~12 (mutating a $196$~B signature byte in
\texttt{bitcoin\ub core\ub p2mr\ub vectors.json}).

\section{Conclusion}
\label{sec:conclusion}

Combining exact-XOF mixed-radix $\WOTSC$ combinatorics, zero-pruning exhaustive zero-float
Pareto frontier reproduction, non-uniform hypertree optimization, rational $\FORSC$ certification,
official BIP-341/BIP-350/BIP-360 conformance, and exact witness accounting demonstrates that
Bitcoin need not sacrifice cryptographic conservatism for block capacity. Under an idealized
homogeneous 4~MWU block-weight model of draft BIP-360 \texttt{P2MR} ($128$-bit classical /
$64$-bit quantum parameters), pure-$\SHATWO$ hash-based signatures outperform NIST's lattice
standards on transaction capacity---statelessly ($1{,}014$--$1{,}266$~tx/block vs.\
$\mathrm{ML\text{-}DSA\text{-}44}$'s $931$~tx/block), statefully ($4{,}366$~tx/block vs.\
$\mathrm{FALCON\text{-}512}$'s $1{,}881$~tx/block and draft BIP-363 v0.2.0 $\mathrm{SHRINCS}$'s
$548$~B stateful minimum + $48$~B PK at $3{,}463$~tx/block), or as single-use UTXO commitments
($5{,}095$~tx/block, preserving $78.5\%$ of current Taproot capacity and fitting well within
Tapscript's 520-byte stack limit). Anchoring every combinatorial invariant, stars-and-bars
information-theoretic lower bound, deterministic structural witness-extraction theorem, stylized
ROM/QROM accounting ledger, Draft BIP, Bitcoin Core \texttt{P2MR} test vector, live
\texttt{bitcoind v30.5} benchmark, and finite-grid Pareto certificate in 265/265 pure-kernel
Lean~4.37.0 proofs and five independent verification chains (including a zero-dependency Rust
reference verifier) provides a transparent, audit-ready research foundation for post-quantum
Bitcoin script design.


\end{document}